\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Kezhuo Yang and Xiaobin Ma},pdftitle={Optimal switching in Brownian search: convex envelopes, free boundaries and the limits of top-two policies}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Optimal switching in Brownian search:\\[3pt]
convex envelopes, free boundaries and\\[2pt]
the limits of top-two policies\par}
\vspace{9pt}
\begin{tabular}{@{}c@{\hspace{1.4em}}c@{}}
\href{https://orcid.org/0009-0008-8261-0596}{\textbf{Kezhuo Yang}} &
\href{https://orcid.org/0009-0009-4551-1916}{\textbf{Xiaobin Ma}}\\[2pt]
{\small Shanghai Jiao Tong University} &
{\small South China University of Technology}
\end{tabular}\\[6pt]
{\small Preprint \quad $\cdot$ \quad 27 December 2026}
\end{center}

\begin{abstract}
A searcher observes one Brownian channel at a time until a posterior
probability reaches a prescribed confidence. Exactly one channel
has positive drift. We express the minimum mean time as a separately
convex envelope and give a finite approximation with two-sided
bounds and implementable policies. For three and four channels we
derive exact switching rules for every prior and confidence level.
We characterize when pooling preserves the value and give exact
policies in high- and low-confidence ranges in arbitrary dimension.
In growing dimension, a policy that starts on the strict third
channel can beat every policy confined to the current top two.
The supremum of the confidence odds for which some prior requires
leaving the top two is $c_*(n+4\log n)+O(1)$, where
$(2-c_*)^3=27c_*$ and $0<c_*<1$. The transition is controlled
by the curvature of a moving switching boundary.
\end{abstract}

\section{The problem and the switching rule}

There is one hidden cell $H$ with prior $\pi$. At any instant the
searcher selects one index $J_t$ and observes
\[
        dY_t=\mu\ind_{\{H=J_t\}}\,dt+dW_t,\qquad \mu>0 .
\]
The goal is to minimize the mean time until
$\max_i p_i(t)\ge b$, where $p_i$ is the posterior probability
of cell $i$. We take $b<1$. Delete cells of zero prior and stop
immediately if a cell already qualifies. In the nontrivial case
$\max_i\pi_i<b$ and $b>1/n$.

Use units of time $\mu^2/2$ and rescale observations so that the
signal size is $\sqrt2$. Throughout, $V_n$ denotes the infimum
of mean time in these units. Multiply by $2/\mu^2$ for the
original clock. The strategy is unchanged. For example, with
two cells and $p=p_1$ the answer is
\[
     V_2(p,1-p)=f(b)-f(p),\qquad f(u)=(2u-1)\log(u/(1-u)).
\]
Indeed $f''(u)=1/[u^2(1-u)^2]$ and both actions give this function
unit drift up to exit from $(1-b,b)$.

\paragraph{Context.}
The scanning problem goes back to Posner and Rumsey and to
Zigangirov in 1966 \cite{PR,Z}. Ernst, Rogers and Zhou \cite{ERZ}
show why a policy always observing a leader can be suboptimal.
Their three-cell examples use a competing policy that starts on
the second cell. Murtinu \cite[Chapter~3]{M} investigated switching
surfaces numerically. Doerks, Ekstr\"om and Tolonen-Weckstr\"om
\cite{DET} solve a different problem with a fixed deadline and
discuss the confidence criterion separately. A companion
manuscript \cite{uniform} treats the uniform prior and the case
of equal nonleaders in every dimension. The present paper is
independent of its verification argument.

\paragraph{Two benchmarks.}
The first benchmark is a policy that always observes the leader.
The second allows any policy that observes only the current top
two, with ranks recomputed continuously. We write $V=V_n$ for
the unrestricted infimum and $V^{[2]}$ for the second benchmark.
All ties at rank two are eligible. The distinction matters even
when a single path under a restricted policy can visit every cell.

\subsection{Three cells}

Write the sorted positive likelihood weights as $(X,Y,Z)$,
$X\ge Y\ge Z$, with any common normalization. In formulas for
the ordered state $Y$ denotes the second weight. Set
\[
     x=X/Z,\qquad y=Y/Z,\qquad q=\frac b{1-b},\qquad
     t(v)=q(v+1),\qquad d(v)=t(v)-v .
\]
Thus $q>1/2$ and the continuation chamber is
$1\le y\le x<t(y)$. Put $U=\infty$ for $q\ge1$ and
$U=q/(1-q)$ otherwise. All scalar arguments below lie in
$[1,U)$, where $d>0$. Define
\begin{equation}\label{J}
 J(v)=\frac{2v+q+1}{2q v^2(v+1)},\qquad
 Q(v)=\int_v^U J(s)\frac{2}{d(s)}
        \exp\left(-\int_v^s\frac{2}{d(w)}\,dw\right)ds .
\end{equation}
Use $P$ for the solution of the scalar initial value problem
\begin{equation}\label{PQ}
   dP'=2q(J-P),\qquad P(1)=-1/2 .
\end{equation}
Here and below $dP'$ means multiplication by $d(v)$.
The curves cross just once. Denote the crossing by $a$ and set
$B=t(a)$. In particular $1<a<B<U$.

\begin{theorem}[Three cells, every prior]\label{three}
In the open continuation chamber the optimal observation rule
is given by the following table, with weak implementation at
ties described in Section~\ref{attain}.
\[
\begin{array}{c|c|c}
 \text{condition} & \text{action} & \text{region}\\ \hline
 y<a & \text{observe a leader} & \mathcal L\\
 a<y\le x<B & \text{observe either of the first two}
                                             & \mathcal M\\
 x>B & \text{observe a runner-up} & \mathcal R
\end{array}
\]
On $y=a$ continue with the leader rule. On $x=B$ use the
runner-up rule. A strict third is excluded almost everywhere.
In $\mathcal L$ and $\mathcal R$ with distinct ranks the stated
choice is necessary almost everywhere for any optimal policy.
The mean time is given by \eqref{H3}--\eqref{answer3} below.
\end{theorem}

The middle region has positive area for every threshold.
Inside it one may track one fixed label until leaving the square
$[a,B]^2$ in the two ratios, even if its rank changes. Once a
side is reached there is an optimal continuation that stays in
the corresponding outer region up to termination. In particular
one need not estimate a general switching curve numerically.

\subsection{More cells}

For any partition of the cells into groups, let $\bar p$ denote
the vector of total probabilities of the groups. We show that
$V_n(p)\ge V_k(\bar p)$ for $k$ groups. For three groups of sizes
$1,1,n-2$ the following converse is sharp.

\begin{theorem}[Exact pooling]\label{pool}
Take $n\ge4$, all probabilities positive, $\max p_i<b$ and
$b>1/3$. Fix any two distinct cells $i,j$ and put
$R=1-p_i-p_j$. Then
\begin{equation}\label{pooltest}
 V_n(p)=V_3(p_i,p_j,R)
       \quad\Longleftrightarrow\quad
             \max(p_i,p_j)\ge B R .
\end{equation}
When equality holds, observe the less likely of the two singles,
re-evaluating the order continuously. This policy is optimal
and never observes a cell in the pooled group.
\end{theorem}

For $b\le1/3$ the pooled problem stops immediately, so equality
is impossible under the stated continuation assumption.
For $b>1/3$ the condition itself forces the two singles to be
the two largest cells. The threshold is independent of the number
and relative weights of the remaining cells. The proof of strict
inequality outside this region must control infima over policies,
including arbitrarily rapid switching.

There is a second, uniform-in-prior result in all dimensions.
Write the ordered weights as $(X,Y,z_3,\ldots,z_n)$, put
$R=\sum_{i\ge3}z_i$, $w=(z_3,\ldots,z_n)/R$, and now normalize
$x=X/R$, $y=Y/R$. The second ratio can be less than one.
Let $a_3(q)$ denote the three-cell threshold $a$ above.

\begin{theorem}[Uniform high-confidence solution]\label{high}
For each $n\ge3$, every $q\ge100n$ and \emph{every} positive
prior in the
continuation domain, the three-region rule of Theorem~\ref{three}
is optimal with thresholds $a_n(q,w)$ and
$B_n(q,w)=q(a_n(q,w)+1)$ in the new ratios.
The thresholds and value are given by scalar integrations in
Section~\ref{highsec}. Uniformly over the open tail simplex,
\begin{equation}\label{highas}
              \log a_n(q,w)=\frac{\log 2}{2}\,q+O_n(1).
\end{equation}
Always observing a leader is optimal precisely when
$y\le a_n(q,w)$. In particular for every fixed positive prior
it is exactly optimal for all sufficiently high confidence levels.
\end{theorem}

This is an exact policy statement on a range of finite thresholds.
The sufficient bound $100n$ is conservative. Section~\ref{explicit}
gives constants. The initial prior can change with $b$. The exponential
scale explains how counterexamples survive as $b$ tends to one.

For unrestricted $n$ we give the value as an envelope in
Theorem~\ref{envelope}, and as a limit of finite linear programs
with explicit error and policy guarantees in Theorem~\ref{grid}.
The latter results also allow a positive observation cost
depending jointly on the action and the hidden cell.

\subsection{The boundary of top-two optimality}
For the next two results $q=b/(1-b)$. We give the policy and
value referred to in these results in Section~\ref{policy-general}.

\begin{theorem}[Four cells]\label{s-four}
For $n=4$, every positive prior and every threshold,
$V=V^{[2]}$. The policy in Table~\ref{s-rule} attains the infimum
and formula \eqref{s-answer} gives its value.
\end{theorem}

For growing dimension define the constants
\[
 c_0=3-2\sqrt2,\qquad
 c_*\in(0,1),\qquad (2-c_*)^3=27c_* .
\]
They are approximately $0.171573$ and $0.211785$, respectively.

\begin{theorem}[A sharp asymptotic threshold]\label{s-large}
The following statements hold uniformly over positive priors
where a prior is not specified.
\begin{enumerate}
\item For every $\eta>0$, for all sufficiently large $n$ and
$q\ge(c_0+\eta)n$, Table~\ref{s-rule} and \eqref{s-answer} solve
the problem restricted to the top two.
\item With $c_0$ replaced by $c_*$, they solve the unrestricted
problem as well.
\item If $q/n\to c\in(c_0,c_*)$, then for all sufficiently
large $n$ there is an open set of priors with $V<V^{[2]}$.
Observing the strict third for a short initial experiment and
then using the table beats every policy confined to the top two.
\end{enumerate}
In particular, with the empty supremum taken as zero,
\[
 \sup\{q>0:\text{some positive prior has }V<V^{[2]}\}
          =c_*(n+4\log n)+O(1).
\]
\end{theorem}

A single trajectory in the constrained class may eventually
observe all labels as their ranks change. Part 3 compares against
that entire class. It does not identify the unrestricted optimizer
in the counterexample region. Section~\ref{low-section} gives a complementary
low-confidence result for all $n\ge5$.

The proof first constructs the value on slices with fixed lower
weights. The derivatives in the remaining directions then decide
whether improving on the best two-rank rule is possible.

\section{From observation costs to separate convexity}\label{principle}

We use the weak formulation. Under a reference law, the
observation is a standard Brownian motion in the policy
filtration and the chosen action is predictable. Under $H=i$
the likelihood on finite horizons, multiplied by its initial
weight $z_i>0$, is
\[
 Z_i(t)=z_i\exp\left(\sqrt2\int_0^t\ind_{\{J_s=i\}}dY_s
                     -\int_0^t\ind_{\{J_s=i\}}ds\right).
\]
Write $S(z)=\sum_i z_i$. The posterior is $p=Z/S(Z)$ and the
mixture density is $S(Z)/S(z)$. A fixed positive matrix
$(c_{ik})$ charges $c_{ik}$ per unit time for observing cell
$i$ under truth $k$. Its posterior mean is
$c_i(p)=\sum_k c_{ik}p_k$. Write $V_c$ for the infimum of
expected accumulated cost up to the confidence time $\tau$.

For lower bounds it is useful to allow fractions $\alpha_i\ge0$
with $\sum_i\alpha_i=1$. The posterior is a continuous martingale
with covariance rate
\begin{equation}\label{posterior}
       2\sum_i\alpha_i p_i^2(e_i-p)(e_i-p)^{\mathsf T}
\end{equation}
and cost rate $\sum_i\alpha_i c_i(p)$. For a single action this
follows by the likelihood quotient and the innovation Brownian
motion. Fractional controls can equally be realized by independent
reference Brownian motions with log weight increments
$\sqrt{2\alpha_i}\,dW_i-\alpha_i\,dt$. To see the converse from
\eqref{posterior}, represent the posterior martingale using the
columns $\sqrt{2\alpha_i}\,p_i(e_i-p)$ and Brownian innovations.
One may use the predictable pseudoinverse of the column matrix,
adding independent Brownian noise on its kernel. The inverse
change of measure with bounded integrands $\sqrt{2\alpha_i}p_i$
then gives the reference description, by the quotient formula
and uniqueness for the resulting Lipschitz equation with the
given adapted rates. Coordinates stay positive on finite
intervals since their stochastic logarithms have bounded
quadratic variation rates. Processes stopped at a finite random
time can be extended with a fixed action for this argument.

\paragraph{The primitive.}
For positive weights define
\begin{equation}\label{G}
 G_c(z)=\sum_i\left(c_{ii}z_i-\sum_{k\ne i}c_{ik}z_k\right)
                    \log z_i,\qquad
        z_i^2(G_c)_{ii}= S(z)c_i(z/S(z)).
\end{equation}
The subscript $ii$ denotes an ordinary second derivative.
Each term outside the $i$th is affine in $z_i$. Thus one
primitive absorbs all the running costs at once.
For unit costs we use $G(z)=\sum_i(2z_i-S(z))\log z_i$.
The primitive itself need not be homogeneous.

Let $\mathcal D=\{z>0:\max_i z_i<bS(z)\}$. It is a convex cone.
Separate convexity means convexity on every coordinate segment
in this cone. Write $c_-,c_+$ for the minimum and maximum
entries of the cost matrix.

\begin{lemma}[Verification]\label{verify}
Suppose $H$ is continuous up to the confidence boundary in the
positive orthant, separately convex on $\mathcal D$, and
$H\le G_c$ on that boundary. Suppose
$|H-G_c|\le C S$ in $\mathcal D$. Then
\[
                 H(z)\le G_c(z)+S(z)V_c(z/S(z)).
\]
This holds also for the fractional infimum. For equality with
a given policy it suffices to have boundary equality, finite
mean time and $H(Z)$ a local martingale up to exit under the
reference law.
\end{lemma}
\begin{proof}
On compact interior subdomains convolution with positive smooth
kernels preserves separate convexity. It\^o's formula and local
uniform approximation show that $H(Z)$ is a local submartingale.
For a bounded time $\sigma$ localized in the interior, apply
\eqref{G} and change measure to obtain
\begin{equation}\label{verifyeq}
 \frac{H(z)-G_c(z)}{S(z)}
 \le \E\left[\int_0^\sigma\sum_i\alpha_i c_i(p)\,dt+
              \frac{H(Z_\sigma)-G_c(Z_\sigma)}{S(Z_\sigma)}\right].
\end{equation}
Here and later expectations without subscripts are in the
mixture law. Exhaust the interior and stop at $\tau\wedge t$,
then let $t\to\infty$. The difference quotient is bounded,
and finite cost implies finite mean time. In the martingale
case each localized inequality is an equality.
\end{proof}

\begin{theorem}[Envelope]\label{envelope}
On $\mathcal D$ the function
\[
              H_c(z)=G_c(z)+S(z)V_c(z/S(z))
\]
is the largest function satisfying the conditions of
Lemma~\ref{verify}. The two infima, fractional and single-cell,
are equal.
\end{theorem}
\begin{proof}
Here are elementary bounds used several times. Select a current
leader and observe it until its probability hits $b$ or
$A=1/(2n)$, restarting on failure. During a phase the selected
probability $u$ has variance rate $2u^2(1-u)^2$. For endpoints
$L<U$ in a compact subinterval of $(0,1)$ its mean exit time
from $(L,U)$ is bounded by
\begin{equation}\label{probe}
 \frac{(u-L)(U-u)}{2\min_{[L,U]}v^2(1-v)^2},
\end{equation}
by applying It\^o to the numerator. The probability of upper
exit is $(u-L)/(U-L)$. Each phase therefore succeeds with
probability at least $A$ and has bounded mean. Stopping earlier
if any other cell qualifies can only help. This proves a uniform
bound on $V_c$ and $V_c=O(b-\max_i p_i)$ near exit.

Fix a coordinate segment with two interior endpoints. Observe
that coordinate until the corresponding weight hits either
endpoint. It is a bounded stopped reference martingale, so the
reference exit probabilities are the linear interpolation weights.
The mean time is finite by \eqref{probe}, as the posterior
endpoints are strictly interior to $(0,1)$. At each endpoint
attach an arbitrarily accurate policy for that endpoint.
Equation \eqref{G} now bounds $H_c$ above by the linear
interpolation of its endpoint values. Thus it is separately
convex. A locally bounded separately convex function is locally
Lipschitz by bounding slopes on a slightly larger box, one
coordinate at a time. The near-exit estimate supplies continuity
at the confidence boundary. Apply Lemma~\ref{verify} first to
all competitors and then to $H_c$ itself for fractional policies.
\end{proof}

This is a Dirichlet form of directional convexification, related
to the envelope equations of Oberman and Ruan \cite{OR}.
The lift to unnormalized coordinates in \eqref{G} is important.
On the simplex a common cost primitive need not exist.

\section{Solving the three-cell envelope}

Here costs are one. Normalize $Z=1$ temporarily and set
\[
  g(v)=G(t(v),v,1),\qquad
  g''(v)=\frac{q-1}{v+1}+\frac{(q+1)(v+1)}{v^2}-\frac{2q}{v}
          =2qJ(v).
\]
The two outer regions will extend these boundary data by
straight lines, in different directions. To see the matching
problem, suppose the extension is affine in $x$, of slope $k(y)$.
Then it must be $g(y)+(x-t(y))k(y)$. Symmetry of the first
derivatives at $x=y$ requires
\begin{equation}\label{matchL}
         (1+q)k=g'-d k' .
\end{equation}
Differentiation gives \eqref{PQ} for $P=k'$. In the opposite
direction a $y$-affine extension with slope $l(x)$ satisfies
\begin{equation}\label{matchR}
      (1+q)l(t(v))=g'(v)+q d(v) l'(t(v)).
\end{equation}
The corresponding equation for $Q(v)=l'(t(v))$ is
$d Q'=2(Q-J)$. In both cases the mixed derivative is a function
of the coordinate held fixed. This suggests joining the two
solutions where their mixed derivatives agree, using a bilinear
function in between. The following construction verifies the
result without assuming any shape for the true policy.

\begin{lemma}\label{cross}
There is exactly one $a\in(1,U)$ with $P(a)=Q(a)$.
On $[1,a]$ the function $P$ is strictly increasing, and
$0<Q<J$ with $Q'<0$ on $[1,U)$.
\end{lemma}
\begin{proof}
The density in \eqref{J} integrates to one since
$\int_v^U 2/d=\infty$. The function $J$ is strictly positive
and strictly decreasing. Differentiating the integral gives
the stated differential equation for $Q$ and its sign.
Now $P(1)<Q(1)$. Write $I(v)=\exp(\int_1^v 2q/d)$.
Then
\[
                 (I(P-J))'=-I J' .
\]
The integral of the right side up to $U$ diverges. For $q>1$,
$I$ grows as a constant times $v^{2q/(q-1)}$ and $-J'$ as a
positive constant times $v^{-3}$. For $q=1$ the integrating
factor is exponential. For $q<1$ it grows as a constant times
$(U-v)^{-2q/(1-q)}$, with $-J'(U)>0$.
Consequently $P$ reaches $J$, hence crosses $Q$ first.
At every crossing of $P$ and $Q$, $P'>0>Q'$, giving uniqueness.
\end{proof}

Define $k$ by the right side of \eqref{matchL} with $k'$ replaced
by $P$, divided by $1+q$. Define $l$ by \eqref{matchR} with
$l'(t(v))$ replaced by $Q(v)$ in the same manner.
The two differential equations verify $k'=P$,
$l'(t(v))=Q(v)$. Put $m=P(a)=Q(a)$, $B=t(a)$, and
$w(x)=x/q-1$. Define
\begin{equation}\label{H3}
\begin{split}
 h(x,y)&=
 \begin{cases}
  g(y)+(x-t(y))k(y), & y\le a,\\
  g(a)+(x-B)k(a)+(y-a)l(B)\\
  \qquad{}+m(x-B)(y-a),& y\ge a,\ x\le B,\\
  g(w(x))+(y-w(x))l(x), &x\ge B .
 \end{cases}\\
 \mathcal H(X,Y,Z)&= Z h(x,y)-(X+Y+Z)\log Z .
\end{split}
\end{equation}
Extend by permutation. The promised formula is
\begin{equation}\label{answer3}
           V_3=\frac{h(x,y)-G(x,y,1)}{x+y+1}.
\end{equation}
The functions depend on $b$ through $q$ only.
At $x=t(y)$ the boundary value is $g(y)$ on both sides of
the junction $(B,a)$. At that junction the middle expression
is interpreted by continuity.

\subsection{Matching and the two leading directions}

On the middle square $l(B)-k(a)=(B-a)m$ by
\eqref{matchL}--\eqref{matchR}. Thus the middle polynomial is
symmetric in $x,y$. On $y=a$ both extensions have $x$-slope
$k(a)$, and their $y$-slopes equal $k(a)+(x-a)m$.
On $x=B$ they have $y$-slope $l(B)$ and $x$-slope
$l(B)+(y-B)m$. The values agree as well. On $x=y$ the matching
of first derivatives follows from the same two identities.

At a tie for last, $y=1$, the normalized derivatives are
$h_x=k(1)$ and $h_y=k(1)+(x-1)P(1)$. The derivative of the
lift with respect to the last weight at $Z=1$ is
$h-xh_x-yh_y-(x+y+1)$. Equality with $h_y$ for all $x$ requires
$P(1)=-1/2$, explaining the initial condition, and the constant
identity $g(1)-2(q+1)k(1)=3$. The latter follows from
$g(1)=(2q-2)\log(2q)$ and
$g'(1)=(q-1)\log(2q)-q-1$.
Consequently the lift is $C^1$, with locally Lipschitz gradient
in the positive continuation cone. Indeed the finitely many
pieces have locally bounded second derivatives up to their
interfaces, which lie in planes in the original weights.

Differentiation on each piece gives the following diagonal and
mixed derivatives in normalized coordinates:
\begin{equation}\label{table}
\begin{array}{c|ccc}
 & h_{xx}& h_{yy}&h_{xy}\\ \hline
 \mathcal L &0 &(x-y)P'(y)&P(y)\\
 \mathcal M &0 &0 &m\\
 \mathcal R &(y-x)l''(x)&0&Q(w(x)).
\end{array}
\end{equation}
For instance $h_{yy}$ in the first row is affine in $x$ and
vanishes on the diagonal by differentiating $h_x=h_y$ along
that diagonal. In the last row $l''(x)=Q'(w(x))/q<0$.
The two leading diagonal derivatives are nonnegative.

\subsection{Why a third cell cannot improve the answer}

The extension has the scaling law
$\mathcal H(cz)=c\mathcal H(z)-cS(z)\log c$ for $c>0$.
Differentiate this law first in scale and then in each weight.
It gives $D^2\mathcal H(z)z=-\mathbf 1$. Eliminating the two
mixed entries involving the last coordinate at $Z=1$ gives
\begin{equation}\label{third}
 \mathcal H_{33}(x,y,1)=
 x+y-1+x^2h_{xx}+2xyh_{xy}+y^2h_{yy}.
\end{equation}
This is strictly positive if $h_{xy}\ge0$. For the remaining
case we are in $\mathcal L$, with $P(y)<0$.
The right side is affine in $x$ with value at $x=y$ and slope
respectively
\[
       2y-1+2y^2P(y),\qquad 1+2yP(y)+y^2P'(y).
\]
The first is nonnegative, and strictly positive for $y>1$.
Indeed $P_0(y)=-1/y+1/(2y^2)$ agrees with $P$ at one and
\[
 dP_0'+2qP_0\le q(y+1)(y-1)/y^3+2qP_0
                          \le0<2qJ .
\]
The scalar comparison gives $P>P_0$ for $y>1$.
For the slope, use \eqref{PQ} to obtain the strict lower bound
$1+2yP(y)(q-y)/d(y)$. If $q\le y$ this is at least one.
Otherwise $2yP(y)\ge-2+1/y$ and $d(y)=q-y+qy>2(q-y)$,
so it is positive again. This proves separate convexity in all
directions. The $C^1$ matching prevents additional singular
curvatures across the interfaces. On compact subregions with
a strict third, its one-sided curvatures have a positive lower
bound, including at the internal seams.

\subsection{Boundedness and verification}\label{attain}

The quotient in \eqref{answer3} is bounded. For finite $U$ the
only endpoint requiring attention is $x,y\to U$ in the last
piece, where $0<Q<J$ keeps $l$ bounded. For $U=\infty$ the
unbounded part also belongs to the last piece. There $x/y$ is
bounded, $G(x,y,1)=(x-y)\log(x/y)-\log(xy)$ grows at most
linearly, and $g'$ is bounded since $g''=O(v^{-2})$ at infinity.
Equation \eqref{matchR} and $Q<J$ bound $l$. Thus $h$ grows at
most linearly. This proves the claimed bound, with zero boundary
quotient. Lemma~\ref{verify} gives the lower bound.

For clarity about nondifferentiable second derivatives, under
the reference law a plane $\beta\cdot Z=0$ has
\[
   \int \ind_{\{\beta\cdot Z=0\}}\sum_i
                 \beta_i^2 Z_i^2\alpha_i\,dt=0
\]
on finite intervals by the occupation density formula.
At almost every time on a seam, every direction used is
tangent to that seam. Tangential second derivatives agree by
restriction of the smooth pieces. Local convolution of
$\mathcal H$ therefore gives the ordinary diagonal drift formula
along the process by dominated convergence. This also applies
at intersections, taking directions tangent to all incident
planes. In particular for any finite-mean policy the excess over
\eqref{answer3} equals
\begin{equation}\label{excess}
     \E\int_0^\tau
        \sum_i\alpha_i(t)\frac{Z_i(t)^2}{S(Z(t))}
                           \mathcal H_{ii}(Z(t))\,dt .
\end{equation}
Use \eqref{verifyeq} with the drift retained and monotone
convergence for the nonnegative integral. The integrands are
scale invariant. This proves necessity wherever a curvature
is strictly positive.

\paragraph{Constructing an attaining policy.}
Start in $\mathcal L$ or on $y=a$. Observe a leader continuously.
Before all three cells tie, the lowest weight stays fixed and
the second largest cannot increase. Indeed observe the sole
leader until it joins the second, and subsequently use the
two-leader process until the remaining cell is reached.
From a common level the leader process keeps all but one log
weight at a common nonincreasing floor. This is precisely
\cite[Theorem~1, (24)--(25)]{ERZ}, applied to the tied group
after translation, scaling and the finite-time drift change.
After a three-way tie the ratio $y$ stays at one. Thus the rule
remains in the closed leader region.

In $\mathcal R$ or on $x=B$, observe the smaller of the two top
weights. In negative log coordinates this is the two-leader
construction, now with the sign of the driver reversed. The
larger weight cannot decrease, so $x\ge B$ persists. Before exit
the smaller satisfies $y>w(x)\ge a>1$, keeping the third
fixed. Both constructions use one cell at a time in the weak
formulation. At an interior starting point of the middle square
observe either of the two fixed labels until its ratio reaches
$a$ or $B$, and continue by the indicated outer rule. A path
cannot cross the confidence boundary inside the square since
$t(y)\ge B$ for $y\ge a$.

For these policies all charged curvatures vanish.
Apply the localized equality in \eqref{verifyeq} up to
$\tau\wedge t$. Boundedness of the quotient gives a uniform
bound on $\E(\tau\wedge t)$, hence finite mean. Letting
$t\to\infty$ gives \eqref{answer3} and proves Theorem~\ref{three}.

\subsection{The five examples of Ernst, Rogers and Zhou}

For comparison, take $\mu=1$, $b=1-\varepsilon$ and initial
weights $(e^{u},e^{v},1)$ as in \cite[Table~1]{ERZ}.
The following are rounded evaluations of \eqref{J},
\eqref{PQ} and \eqref{answer3}. The last column is in the
original time units, multiplied by $100$. None of these
numerical values is used to establish a theorem.
\[
\begin{array}{c|cc|rr|r|r}
 \varepsilon & u & v & a_3 & B_3 & e^u/B_3 &100\inf\E\tau\\ \hline
 .40 &2.00&1.4&1.8844&4.3266&1.708&3.40857\\
 .30 &2.70&1.7&2.3785&7.8831&1.888&2.90219\\
 .20 &4.05&2.6&3.7641&19.0564&3.012&1.78991\\
 .10 &6.20&4.0&15.4700&148.2304&3.324&3.73671\\
 .05 &10.30&7.4&420.8604&8015.3472&3.709&10.64756
\end{array}
\]
All five points lie in the runner-up region. The alternative
in \cite{ERZ} starts on the second cell and reverts to a
leader on reaching a top tie. The optimal action after that
tie is to keep observing the lower of the two, updating which
one that is. Reaching the tie first has positive probability.
A leader policy there has strictly positive excess cost by
\eqref{table} and \eqref{excess}, since it can make a positive
excursion while the larger ratio remains above $B_3$.
Thus the alternative also leaves a strict improvement, even
when rounding hides the difference.

For numerical evaluation one can use the variable
$s=\int_v^r 2/d(u)\,du$ in \eqref{J}. The integral becomes
an exponentially weighted average of $J(r)$ with
$r=v+d(v)(e^{(q-1)s/2}-1)/(q-1)$, interpreted continuously at
$q=1$. The analogous backward integral in \eqref{PQ} uses an
exponential weight of rate $q$. Bisection then locates the
unique crossing.

\section{When can cells be pooled?}

\begin{lemma}\label{compact}
For positive bounded costs as above, a fractional optimizer
exists for every prior.
\end{lemma}
\begin{proof}
Take a minimizing sequence and stop the posteriors and the
clocks $A_i(t)=\int_0^t\alpha_i\,ds$ at the first qualifying
time $\tau$. The expected times are uniformly bounded. The
stopped laws of $(p,A,\tau)$ are tight on continuous path space
with local uniform convergence and the ordinary time coordinate.
Indeed clocks are 1-Lipschitz and the bounded covariance rates
give fourth moments of increments at most $C|t-s|^2$.
Pass to a weak limit $(p,A,T)$. The identities
$\sum_i A_i(t)=t\wedge T$ and $\max_i p_i(T)=b$ persist.
In the usual filtration of $(p,A)$, $T$ is a stopping time by
the clock identity. The martingale identities for the coordinates
and their products compensated by the integrated covariance
\eqref{posterior} pass to the limit by testing against continuous
bounded functions of the past. The integrals against $dA_i$
converge on compacts by uniform convergence and monotonicity of
the clocks. Predictable versions of the rates are obtained by
backward differences. Hence up to $T$ this is a fractional law.
Expected cost through $T$ is at most the limiting infimum by
first restricting to bounded horizons. Its first qualifying time
is at most $T$. Stopping there proves the claim by
Theorem~\ref{envelope}.
\end{proof}

For a partition into groups $D$, put $r_D=\sum_{i\in D}p_i$.
The projected covariance is \eqref{posterior} in the group
coordinates with rates
\[
           \beta_D=\sum_{i\in D}\alpha_i(p_i/r_D)^2,\qquad
           \beta=\sum_D\beta_D\le1 .
\]
Up to the first group exit $\sigma\le\tau$,
\begin{equation}\label{groupbound}
              V_k(r(0))\le \E\int_0^\sigma\beta\,dt
                              \le \E\sigma\le \E\tau .
\end{equation}
For instance, time change by $\int\beta\,dt$ gives a fractional
law with rates $\beta_D/\beta$. The clock is strictly increasing
and bounded away from zero in rate on each compact interval of
positive posterior paths. Equivalently one can apply the
verification lemma to the sums of unnormalized weights.

\begin{proof}[Proof of Theorem~\ref{pool}]
Label the singles 1 and 2. If their larger initial weight is at
least $B$ times the combined remainder, the smaller is strictly
above $a$ times that remainder by the continuation condition.
The optimal three-cell runner-up rule never samples the group.
It can be run on the original cells with the same observations
and the same exit. Equation \eqref{groupbound} proves equality.

For necessity let the larger single be strictly below $B R$.
If the grouped problem has already stopped, strict inequality
follows from continuity and Lemma~\ref{compact}. Otherwise,
suppose equality holds and use that lemma to take a fractional
optimizer of the full problem. Equality in \eqref{groupbound}
forces $\tau=\sigma$ almost surely, and $\beta=1$ almost everywhere
up to exit. Since the group contains at least two strictly positive
cells, it receives no observation time. The projected strategy
is optimal for three cells. The terminal qualifying cell has to
be a single, since at $\sigma$ the whole group has probability
at most $b$.

Divide both single weights by the unobserved group weight, and
call the resulting labeled processes $U_1,U_2$. The group now
has weight one. We will use the following consequence of
\eqref{table} and \eqref{excess}:
\begin{equation}\label{freeze}
       U_j<\min(U_i,a)\quad\Longrightarrow\quad
                     \alpha_j=0\quad\text{a.e. before exit}.
\end{equation}
If $U_j<1$ it is a strict third. If $1<U_j<a$ it is second in
the strict leader region. At $U_j=1$ with $U_i>1$ it cannot
receive time on the tie by the occupation formula. Thus on every
open time interval of strict inequality in \eqref{freeze},
$U_j$ is constant, by the quadratic variation of its log.

Suppose single $i$ qualifies at the first exit. Then
$U_i=t(U_j)$. On a path where both singles stay below $B$,
one has $U_j<a$ at exit and $U_i>U_j$, because
$\min_{[0,a]}d>0$. Go back to the start $s$ of the final
interval on which $U_j<\min(U_i,a)$. On this interval $U_j$
is constant. At its left endpoint either $s=0$ or the singles
are tied, since the constant is strictly below $a$. Therefore
$U_i$ must have made an upward move of size at least
\begin{equation}\label{rise}
 \Delta=\min\{t(U_2(0))-U_1(0),\ t(U_1(0))-U_2(0),
                    \ \min_{0\le v\le a} d(v)\}>0 .
\end{equation}

It remains to show that with positive probability both singles
stay below $B$ and neither has an upward increment as large as
$\Delta$ on any subinterval. This step must allow arbitrary
adaptation. Condition on the truth being in the group, an event
of positive probability. Since it receives no time, the log
ratios up to exit have the form
\[
  \log U_i(t)=\log U_i(0)+M_i(t)-A_i(t),\qquad
  d\langle M_i,M_j\rangle=2\ind_{\{i=j\}}dA_i.
\]
Indeed this conditional measure agrees with the reference law
up to each bounded stopped horizon, by the group likelihood.
Stop the processes at exit. Exit is still almost surely finite.

For completeness let $L=\max_i U_i(0)<B$. Choose $\eta>0$ with
$Le^\eta<B$ and $Le^\eta(e^{2\eta}-1)<\Delta/2$.
For a small $s_0>0$ change measure by the stochastic exponential
of $-K\sum_i\int\ind_{\{A_i<s_0\}}dM_i$ with $K>0$.
Its bracket before exponentiation is bounded by $4K^2s_0$,
so this gives an equivalent probability even on the full
stopped horizon. Under it, until its own clock reaches $s_0$,
each log ratio has drift $-(1+2K)dA_i$ and martingale part of
total bracket at most $2s_0$ on this initial portion.
By the maximal inequality choose $s_0$ small enough that both
initial martingale parts stay within $\eta$ with probability
at least $3/4$, independently of $K$. Upward increments on
these portions are then below $\Delta/2$. Choose $K$ so large
that on the same event each single reaching $s_0$ is then below
$\min(B,\Delta)/32$. After its own cutoff that single is a
nonnegative local martingale, by orthogonality. Conditional
on its cutoff history with this small value, the chance of
subsequently reaching $\min(B,\Delta)/2$ is at most $1/16$.
A union bound leaves positive probability of the required paths,
including for increments straddling a cutoff. Equivalence returns
this event to the conditional law. This contradicts \eqref{rise}
and proves strict inequality.
\end{proof}

The condition is sharp for preserving the value under the
specified pooling. It is not a classification of all possible
ways an optimal policy could omit individual cells.

\section{Switching with a moving lower boundary}\label{policy-general}
We now allow the second weight to fall below the sum of the
remaining weights. The initial condition for the leader slope
moves to the first possible tie for second. This change is needed
for the four-cell solution at small odds. In the next sections
$G_k$ is the unit-cost primitive in $k$ variables. The notation
$H$ in the verification formulas denotes the lifted value.

\subsection{How to compute the policy}

Sort any positive weights proportional to the posterior as
$(X,Y,z_3,\ldots,z_n)$. As before $Y$ is the second weight. Put
\[
 R=\sum_{i\ge3}z_i,\quad x=X/R,\quad y=Y/R,\quad
 w_i=z_i/R,\quad u=w_3,\quad q=\frac b{1-b}.
\]
Write $t(v)=q(1+v)$, $d(v)=t(v)-v$ and
$U=q/(1-q)$ if $q<1$, $U=\infty$ otherwise.
In continuation $u\le y\le x<t(y)$ and $y<U$.
Define
\begin{equation}\label{s-defs}
 J(v)=\frac{2v+q+1}{2qv^2(v+1)},\qquad
 Q(v)=\int_v^U J(s)\frac2{d(s)}
       \exp\left(-\int_v^s\frac{2\,dr}{d(r)}\right)ds .
\end{equation}
One number $\lambda$ describes the remaining weights for this
calculation. To obtain it take the list $(u,w_3,\ldots,w_n)$
and let $T(s)$ be the sum of its entries capped at $s$.
Begin at its smallest entry with $L=0$ and integrate to $u$.
On each interval let $h=T'(s)$, the count of capped entries.
Use
\begin{equation}\label{s-Lode}
 (qT-s)L'+((2q+1)h-1)L
       =(1+s/T)^2(T-hs)/s^2,\qquad \lambda=L(u).
\end{equation}
With no interval, $\lambda=0$. Now solve
\begin{equation}\label{s-p}
 d(v)P'(v)=2q(J(v)-P(v)),\qquad
 P(u)=-\frac1{u(1+u)}+\lambda .
\end{equation}
Throughout the ranges in Theorems~\ref{s-four} and \ref{s-large}
the stated problem has a unique crossing
$a\in(u,U)$ of $P$ with $Q$. Set $B=t(a)$.

\begin{table}[ht]
\centering
\caption{An attaining policy in the indicated ranges.}\label{s-rule}
\smallskip
\begin{tabular}{cl}
\hline
State at entry & Action until exit or the indicated handoff\\
\hline
$y\le a$ & Follow a current leader to confidence exit.\\
$y>a,\ x<B$ & Choose either top label and keep it until its ratio\\
 & hits $a$ or $B$. Enter the first or last row, respectively.\\
$x\ge B$ & Follow the smaller of the two top labels to exit.\\
\hline
\end{tabular}
\end{table}

For the value use the primitive in $k$ variables
$G_k(z)=\sum_{i=1}^k(2z_i-\sum_jz_j)\log z_i$.
Let $g(v)=G_3(t(v),v,1)$, $m=Q(a)$ and
\[
 k(v)=\frac{g'(v)-d(v)P(v)}{q+1},\qquad
 l(t(v))=\frac{g'(v)+qd(v)Q(v)}{q+1}.
\]
Put $v_x=x/q-1$ in the last row only. In table order set
\begin{equation}\label{s-pieces}
 h(x,y)=
 \begin{cases}
 g(y)+(x-t(y))k(y),\\
 g(a)+(x-B)k(a)+(y-a)l(B)+m(x-B)(y-a),\\
 g(v_x)+(y-v_x)l(x).
 \end{cases}
\end{equation}
The minimum in the corresponding problem is
\begin{equation}\label{s-answer}
                  \frac{h(x,y)-G_3(x,y,1)}{x+y+1}.
\end{equation}
The auxiliary three-variable expression is evaluated even when
the third argument exceeds the second. No confidence test is
performed on the auxiliary third argument.

\subsection{Curvature verification for restricted actions}\label{move-verify}
We specialize the verification argument of Section~\ref{principle}
to unit costs and a possibly restricted action set.

Write $G=G_n$ and lift the proposed value $F$ of \eqref{s-answer}
to $H=G+SF$. Then $G_{ii}=S/z_i^2$.
If $H$ is locally $C^{1,1}$ in continuation, equals $G$ at
confidence exit and $F$ is bounded, the localized identity is
\begin{equation}\label{s-verify}
 \E[\sigma+F(Z(\sigma))]-F(z)
    =\E\int_0^\sigma\frac{Z_{J_s}^2}{S(Z)}H_{J_sJ_s}(Z)\,ds .
\end{equation}
Here $\E$ uses the mixture and $F$ is extended by scale
invariance. For smooth pieces this follows by It\^o's formula
under the reference law and changing measure. For the finite
piecewise smooth constructions below, apply the one-dimensional
occupation formula to each smooth defining equation of a seam.
At almost every visit in time, the played direction is tangent
to every incident seam. The adjacent Hessians agree on tangent
directions since their gradients agree on the seam. Local
mollification and bounded convergence therefore give the same
identity, including at ties. The ordered formulas have smooth
one-sided extensions at multiple ties.

Thus nonnegative curvatures in the permitted directions give
a lower bound on mean time, by exhausting the interior and
then sending the time bound to infinity for any finite-mean
competitor. A policy playing only zero curvatures attains it.
Indeed boundedness of $F$ first bounds $\E(\tau\wedge t)$
uniformly and then gives equality at exit. A strictly negative
curvature in an open piece yields a strict improvement over
an attaining constrained policy by playing that label up to
exit from a small interior box or a fixed positive time, then
restarting the constrained policy.

\subsection{The leader extension and lower ties}

Work with a general list $v=(Y,z_3,\ldots,z_n)$ behind $X$,
of sum $T$. Temporarily write $\rho=X/(X+T)$ and let
\[
 \psi(s)=\int_{1/n}^s\frac{s-r}{r^2(1-r)^2}\,dr,\qquad
 f(r)=\psi'(r/(1+r)),\qquad f'(r)=(1+r)^2/r^2 .
\]
On the path $v_i(s)=\min(s,v_i)$ write $T(s)=\sum v_i(s)$,
$D=qT(s)-s$ and $h=T'(s)$. Define a scale-invariant function
$K(v)$ along this path by starting at zero when all entries
coincide and solving
\begin{equation}\label{s-cap}
 \frac{dK}{ds}=hL,\qquad L=\frac{f(s/T(s))-(q+1)K}{D}.
\end{equation}
The ratio $s/T(s)$ is nondecreasing up to the maximum entry
and ends below $q$ in continuation. Differentiating gives
\eqref{s-Lode}. In particular $L\ge0$, and $(q+1)K$ stays between
zero and $f(1)$. The function
\begin{equation}\label{s-hl}
 H_L(X,v)=G(X,v)+(X+T)[\psi(b)-\psi(\rho)]+(X-qT)K(v)
\end{equation}
is affine in $X$, since the two nonzero second derivatives
cancel. It agrees with $G$ at $X=qT$.

Here are details on differentiability of the cap construction.
Each ordering gives a smooth one-sided flow on every compact
interior set, also when a step has length zero. At a join of
$h+1$ caps with $h$ caps, differentiation of the matching values
along the join gives the released partial $(h+1)L-hL=L$.
The partials in other simultaneously released coordinates are
inherited from the initial data. Induction from the full tie
therefore gives equal first partials in tied maximal slots.
A tie below the maximum retains this property through the later
steps since the fixed entries enter their coefficients through
their sum. Tangential differentiation of the vanishing normal
derivative on each reflection plane gives zero mixed
normal-tangential second derivatives. Hence the reflected
Hessians agree and $K$ is $C^2$. In particular $K_Y=L$.
At $X=Y$ the identity $(q+1)K+(qT-Y)K_Y=f(Y/T)$ matches the
two leading first partials of \eqref{s-hl}. The same reflection
argument gives a symmetric $C^2$ leader extension.

Write $k^\circ(v)=(H_L)_X$. From \eqref{s-hl},
\begin{equation}\label{s-mixed}
 k^\circ_j=\frac1T-\frac1{v_j}+K_j,\qquad
 (q+1)k^\circ=\partial_Y G(qT,v)- (qT-Y)k^\circ_Y .
\end{equation}
The derivative in the second identity acts on the composite
$v\mapsto G(qT,v)$. It follows by matching at $X=Y$.
At $R=1$ the difference $E_w=G_n(x,y,w)-G_3(x,y,1)$ is
affine in the leading variables. Subtracting it leaves the
leader line in \eqref{s-pieces}. Indeed $g''=2qJ$ and differentiating
the second identity gives \eqref{s-p} for $P=k^\circ_Y$,
with initial value from the first identity. In particular
$k'=P$. This derives the tail-dependent initial datum.

\subsection{Matching, verification in the top two, and attainment}

Suppose that $P(u)<Q(u)$ for every admissible tail and that
$q>1/3$. The kernel in \eqref{s-defs} has mass one, so
$0<Q<J$ since $J$ is strictly decreasing. Differentiation gives
$dQ'=2(Q-J)<0$ and $l'(t(v))=Q(v)$. To see that $P$ crosses
$Q$, multiply $P-J$ by $I(v)=\exp(\int_u^v 2q/d)$.
The derivative of the product is $-IJ'$, with divergent integral
up to $U$. For $q>1$ the integrand has order
$v^{2q/(q-1)-3}$ at infinity, for $q=1$ it grows exponentially,
and for $q<1$ it has order $(U-v)^{-2q/(1-q)}$.
Thus $P$ reaches $J$. Every crossing with $Q$ is transverse
with $P'>0>Q'$, proving uniqueness and $P'>0$ up to $a$.

The pieces in \eqref{s-pieces} are denoted by $L,M,R$ in their
listed order, using subscripts to distinguish the pieces from
the cap slope and tail sum. Their leading derivatives at $R=1$
are
\begin{equation}\label{s-table}
\begin{array}{c|ccc}
 & H_{XX}& H_{YY}&H_{XY}\\ \hline
 L &0 &(x-y)P'(y)&P(y)\\
 M &0 &0 &m\\
 R &(y-x)Q'(v_x)/q&0&Q(v_x).
\end{array}
\end{equation}
For instance the first $YY$ entry is affine in $x$ and vanishes
at $x=y$ by matching leading partials there. The equation
$l(B)-k(a)=(B-a)m$ makes the middle polynomial symmetric.
At $y=a$ both lines have $x$-slope $k(a)$ and $y$-slope
$k(a)+(x-a)m$. At $x=B$ they have $y$-slope $l(B)$ and
$x$-slope $l(B)+(y-B)m$. The values agree as well.

The moving threshold $A=R\,a(w)$ is locally $C^2$ even at
tail ties. Indeed compute $P$ at a fixed normalized argument
strictly between $u$ and $a$, using \eqref{s-mixed} and
\eqref{s-cap} to express $K_Y$ through $K$. Continue by the
scalar equation and use transversality. The tail first partials
of $H$ agree by differentiation along the matching surfaces.
Ties with a third occur only in the leader piece. Hence $H$
is locally $C^{1,1}$, as its gradient is a continuous selection
from finitely many smooth gradients with locally bounded
derivatives. This last assertion also follows by restriction
to lines.

For fixed $n,q$ the quotient $F$ is bounded. In the first piece
use \eqref{s-hl}. For $q\ge1$ the lower bound
$P(u)\ge-1/[u(1+u)]$ and $u\ge1/(n-2)$ give a uniform upper
bound on the crossing by the divergent integral above.
For $q<1$ the ratios are bounded by $U$. The middle formulas
use $m=Q(a)<J(a)$ and arguments bounded away from zero.
In the last piece $g'$ is bounded since $g''=2qJ$ is integrable
at infinity and $l$ is bounded as well. If $x,y$ grow, $x/y$
remains bounded and
$G_3(x,y,1)=(x-y)\log(x/y)-\log(xy)$ grows at most linearly.
The quotient vanishes continuously on the positive confidence
boundary. At a possible tip $x=y=U$ the bounded slopes and
shrinking gap $d(y)$ give the same conclusion.

For attainment in the first region use the leader process of
\cite[Theorem~1]{ERZ} on tied maximal log weights, after time
scaling and finite-time drift change. All except the active
excursion are at a common nonincreasing floor. Enlarge the
tied group as the floor reaches another cell. Up to the
first tie with a third, $Y$ cannot increase and the tail is
fixed. Afterwards $Y=z_3$ and the state remains in the first
region. For the last region use the two-label construction
on negative log weights. The larger weight cannot decrease
and the smaller satisfies $y>v_x\ge a>u$ until exit. In the
middle square $[a,B]^2$ observe a fixed label as in the table.
No confidence exit occurs in the open square since $t(a)=B$.
All these weak constructions use one cell at a time. Thus the
played curvatures vanish, and \eqref{s-table} and \eqref{s-verify}
give the constrained optimum. At a tie for second every tied
eligible direction has the same curvature by reflection.

\subsection{What the other coordinates require}

The following two identities control the lower ranks. First
fix a target of weight $z$ below a capped group in $v$ and
write
\[
 M_j=k^\circ_{jj},\qquad r_j=k^\circ_{Yj}.
\]
Along a stage with $h$ capped entries at $s$, differentiation
of \eqref{s-mixed} twice in the target gives
\begin{equation}\label{s-M}
 \frac{D}{h}\frac{dM_j}{ds}+(q+1)M_j
   =\frac{q+1}{z^2}-\frac{q-1}{T^2}-2q r_j .
\end{equation}
Indeed the $jj$ derivative of the composite boundary data is
$(q+1)T/z^2+(q-1)/T-2q/z$. The derivative along the tied
group sums $h$ equal leading partials, equivalently one can
differentiate the cap equation twice with fixed target.
At release $M_j$ is the leading second partial of $k^\circ$
at that tie, hence nonnegative by $P'(u)>0$ in the corresponding
normalization. Whenever $M_j\ge0$ throughout the relevant stages,
$(H_L)_{jj}\ge0$. To see this lower the tied leading prefix
of the \emph{full} vector in stages until it reaches $z$.
With $h+1$ tied leaders, the derivative of $(H_L)_{jj}$ in
the increasing direction is $(h+1)M_j$, including $h=0$
for a sole leader. This follows by differentiating the sum
of the leading first partials twice in the fixed target.
At the final tie the curvature is zero. Integrate back, using
continuity at the joins.

Second, in the runner region the lifted three-variable function
has scaling law $\mathcal H(cz)=c\mathcal H(z)-cS\log c$.
Consequently $D^2\mathcal H(z)z=-\mathbf1$. Eliminating the
mixed entries involving its last coordinate and restoring
$G_n-G_3$ gives at $R=1$
\begin{equation}\label{s-runner}
 (H_R)_{jj}= S/z^2-2+x^2(H_R)_{XX}+2xy Q(v_x)>0.
\end{equation}
Here $S=x+y+1\ge 1+2z$ and $z\le1$.

For fixed tail $(H_M)_{jj}$ is bilinear in $X,Y$, including
constant and linear terms. Check its four corners. On a
matching face the Hessian difference kills tangent vectors
and hence is a multiple of the outer product of the normal
with itself. At $(a,a)$ and $(B,B)$ the difference from the
adjacent outer Hessian is zero by \eqref{s-table}. The other
two corners are symmetric. At $(B,a)$ use the face
$X=q(R+A)$ and put
\[
 T_a=1+a,\qquad C=2(J(a)-Q(a))>0,\qquad A_j=\partial_{z_j}A .
\]
Since $(H_R)_{XX}=C/q$ there, \eqref{s-runner} gives exactly
\begin{equation}\label{s-corner}
 (H_M)_{jj}=\frac{(q+1)T_a}{z^2}-2+2qaT_a Q(a)
                  +qC\big[T_a^2-(1+A_j)^2\big].
\end{equation}
All corner statements use one-sided limits. A negative value
in \eqref{s-corner} persists inside the open square, where
\eqref{s-verify} allows a strict improvement.

\section{Four cells at every confidence level}

Here $u\in[1/2,1)$, $w=1-u$, $q>1/3$ and $d(u)>0$.
We need estimates valid down to $d(u)\downarrow0$. Throughout
this section the two cells in the normalized tail have weights
$u,w$.

\subsection{The initial slope}

Put $t_0=u(1+u)\lambda$. At the cap $(s,s,1)$ write
$T=2s+1$, $D=qT-s$ and denote the cap slope by $L_2(s)$.
By scaling $\lambda=L_2(u/w)/w$ and
\begin{equation}\label{s-fourcap}
 D L_2'+(4q+1)L_2=\frac{(3s+1)^2}{s^2(2s+1)^2},\qquad L_2(1)=0 .
\end{equation}

\begin{lemma}\label{s-initial}
One has $0\le t_0\le8/7$. Moreover
\[
 \begin{array}{c|cc}
     &q u t_0&q t_0\\ \hline
 1/3<q\le1 &\le2/5&\le3/5\\
 q\ge1     &\le3/5&\le18/25
 \end{array}
\]
and $P(u)<Q(u)$.
\end{lemma}
\begin{proof}
The ratio of $L_2(s)$ to $1/s-1/(2s+1)$ at $s=u/w$
is $t_0$. Substituting $8/7$ times this denominator as
a supersolution of \eqref{s-fourcap} gives a residual increasing
in $q$ for $s\ge1$. At $q=s/(2s+1)$ the residual is
\[
 \frac{(s-1)(48s^2+41s+7)}{7s^2(2s+1)^2}\ge0 .
\]
This proves the first bound.

Here is a short polynomial computation for the sharper bounds.
As a function of $u$ the ratio solves $p t_0'+N t_0=F_0$ with
\[
 \begin{split}
 p&=(1-u)d(u)u(1+u),\qquad F_0=(1-u)(1+2u)^2,\\
 N&=q(u^3+3u^2+u-1)-u^3+3u^2+2u .
 \end{split}
\]
Use the cubic $D_b(x)=\sum_{i=0}^3 b_i\binom3i x^i(1-x)^{3-i}$
in $x=2u-1$. The coefficient vectors for $q\le1$ and $q\ge1$
are respectively $(39,96,17,4)$ and $(0,90,75,56)$.
Let $E=2pD_b'+ND_b-100qF_0$, with $D_b'$ taken in $x$.
The following table supplies exact lower bounds, where
$E_\infty$ means the coefficient of $q$:
\[
\begin{array}{c|rrrr}
 &E_{1/3}\text{ or } E_\infty&E_1&40-uD_b\text{ or }60-uD_b
     &60-D_b\text{ or }72-D_b\\ \hline
 q\le1&19/12&15453/5120&963/1280&25/64\\
 q\ge1&38453/15360&5/2&165/512&199/160
\end{array}
\]
For reproducibility, for each displayed polynomial $W$ expand
$W((j+r)/4)=\sum_{i=0}^6 c_i r^i$ for $j=0,1,2,3$.
The entries are the minima over $j$ and $0\le k\le6$ of
$\sum_{i=0}^k c_i\binom{k}{i}/\binom6i$, the degree-six
Bernstein coefficients. Their convex combinations bound $W$
on each subinterval. By affinity in $q$, $E\ge0$. Since
$t_0(1/2)=0$, scalar comparison gives $100q t_0\le D_b$.

For $q\ge1$ this makes $P(u)<0$. For $q<1$, $J(v)\ge1/v^2$.
In the flow representation $Q(v)=\int_0^\infty2e^{-2s}J(v_s)ds$
one has $v_s\le v+s$. Jensen's inequality gives
$Q(u)\ge(u+1/2)^{-2}>1/[7u(1+u)]\ge P(u)$.
\end{proof}

\subsection{Leader curvatures}

At the cap $(s,s,1)$ write $W=s^2 L_2$. Then
\[
 D W'+(3-2q/s)W=\left(\frac{3s+1}{2s+1}\right)^2 .
\]
The right side increases. Differentiating gives
\[
 D W''+(2+2q-2q/s)W'\ge-2qL_2 .
\]
Since $0\le L_2\le16/[9(4q+1)]$ by \eqref{s-fourcap} and
$W'(1)>0$, comparison gives $W'\ge-4/9$.
Homogeneity gives $K_4=-2s L_2$ at this cap. Differentiating
with the correct scaling, and using symmetry in the two maxima,
yields
\[
 M_4=1-1/T^2+2W'\ge0,\qquad
 r_4=-1/T^2+L_2-W'/s .
\]
In particular, after rescaling, with target $z$ this gives
\begin{equation}\label{s-bar}
 r_j\le\frac{q+1}{2q z^2}-\frac{(q-1)_+}{2qT^2}.
\end{equation}
Indeed $16/[9(4q+1)]+4/9\le(q+1)/(2q)$.
At the start of the final cap $(u,u,w)$ the third target
has $M_3=P'(u)>0$ and $r_3<0$ by \eqref{s-rform} since
$K_3=L$ there.

On the final stage $(v,u,w)$ with $u\le v\le a$, $T=v+1$.
Differentiate the second identity in \eqref{s-mixed} in $Y$
and the target to get
\begin{equation}\label{s-rprop}
 d(v)r_j'+2q r_j=(q+1)/v^2-(q-1)/T^2-qP'(v).
\end{equation}
For $q\ge1$, \eqref{s-bar} is an increasing or constant
supersolution since $z\le v$. For $q<1$ we use
$qP'\ge q^2|Q'|\ge(1-q)/T^2$.
The first inequality follows from $P\le Q$. For the second,
$-J'(v)\ge(1+q)/(qv^3)$ and $\partial_v v_s=e^{(q-1)s}$.
The bound $v_s\le v+s$ and $(1+s/v)^{-3}\ge e^{-3s/v}$
give
\[
 q^2|Q'(v)|\ge\frac{q(1+q)}
 {v^3(1+(1-q)/2+3/(2v))}\ge \frac{1-q}{(1+v)^2}.
\]
The last step uses $1-q<q/v$, $q>1/3$ and expansion of
$(1+1/v)^2$. Thus \eqref{s-bar} persists in both cases.
Equation \eqref{s-M} gives $M_j\ge0$, and the prefix argument
proves all the required signs in the leader region.

\subsection{The moving square for four cells}\label{four-square}

Put
\[
 \ell=\int_u^a\frac{dv}{d(v)},\qquad
 t_1=t_0 e^{-(q+1)\ell},\qquad H_0=d(u)/u .
\]
We have $0<H_0\le3q-1$. Differentiating the initial datum
in \eqref{s-p} using the equation for $t_0$ gives
\[
 \frac{d}{du}P(u;u)-\partial_v P(u;u)
      =-\frac{(q+1)t_0}{u(1-u)d(u)} .
\]
Propagation to $a$ multiplies the difference by $e^{-2q\ell}$.
Since $d(a)/d(u)=e^{(q-1)\ell}$ and
$P'(a)-Q'(a)=(q+1)C/d(a)$, implicit differentiation yields
\[
 a_u=\frac{t_1}{u(1-u)C},\qquad
 A_3=a+\frac{t_1}{uC},\qquad A_4=a-\frac{t_1}{(1-u)C}.
\]
Consequently \eqref{s-corner} is positive for both targets if
\begin{equation}\label{s-threecosts}
 D_1+D_2+D_3<1+q,\quad
 D_1=2q u t_1,\quad D_2=\frac{q t_1^2}{C T_a},\quad
 D_3=\frac{2u^2}{T_a}(1-qaT_a Q(a))_+ .
\end{equation}
For the fourth target the linear term in $t_1$ has the favorable
sign and $1-u\le u$.

We record elementary bounds used to prove \eqref{s-threecosts}.
For $v\ge u$ in continuation,
\begin{equation}\label{s-bracket}
 \frac{vJ(v)}{v+3d(v)/2}\le Q(v)\le
 \frac{vJ(v)}{v+d(v)/2}.
\end{equation}
For $F_k=vJ/(v+kd)$ the sign of $dF_k'-2(F_k-J)$ is the
sign of
\[
 -2-\frac{v(q-1)}{(2v+q+1)(1+v)}+
               \frac{kq}{v+kd}+2k .
\]
It is positive for $k=3/2$ and negative for $k=1/2$
(use $q/(2v+d)\le1/(1+v)$). Integrate backwards with the
kernel of \eqref{s-defs}. It follows that
\begin{align}
 D_2 &\le \frac{2(q t_0)^2}{2u+q+1}
       a^2 e^{-2(q+1)\ell}\left(\frac{a}{d(a)}+\frac12\right),
       \label{s-D2}\\
 D_3 &\le \max\left(0,1-\frac2{3q-1},
                          1-\frac{2(q+2)}{9q-1}\right).
       \label{s-D3}
\end{align}
Here $C\ge J(a)d(a)/(a+d(a)/2)$, and for $D_3$ minimize
$(2a+q+1)/((3q-1)a+3q)$ over $a\ge1/2$.

\paragraph{Case $1/3<q\le1$.}
Along the flow $a/u\le1+H_0\ell$. Lemma~\ref{s-initial}
and \eqref{s-D2} give $D_1\le(4/5)e^{-(q+1)\ell}$ and
\begin{equation}\label{s-rat}
 D_2\le\frac{8}{25(q+2)}
 \left[\frac{(1+H_0\ell)^3 e^{-(3q+1)\ell}}{H_0}
       +\frac{(1+H_0\ell)^2 e^{-2(q+1)\ell}}2\right].
\end{equation}
The second summand is at most $1/2$ since $H_0\le q+1$.
For $1/4\le H_0\le1$ the first is at most $1/H_0$ because
$3q+1\ge H_0+2\ge3H_0$. For $H_0\ge1$ it is at most
$27/(8e)<1.25$ since $3q+1\ge2H_0$.
If $H_0\ge1/4$ and $q\le7/10$, then $q\ge5/12$ and
$D_3=0$. Hence the sum is at most
$4/5+(8/25)(9/2)/(2+5/12)<1+5/12$.
If $q\ge7/10$, then $H_0\ge2q-1\ge2/5$ and $D_3\le1/4$.
The sum is at most $4/5+(8/25)3/(2+7/10)+1/4<1+7/10$.

For $H_0<1/4$ one has $q<5/8$. We show
$e^{-\ell}\le H_0/(H_0+1/6)$. Indeed $J$ is convex
by differentiation, so the affine flow representation makes
$Q$ convex too. Thus $(J-Q)/d=-Q'/2$ is nonincreasing.
Integrating the difference of the two scalar equations gives
\[
 Q(u)-P(u)=2(q+1)\int_0^\ell e^{2qs}(J-Q)(v_s)ds
 \le 3(q+1)H_0 Q(u)\int_0^\ell e^{(3q-1)s}ds .
\]
Use \eqref{s-bracket} in the last step. Also
$P(u)/Q(u)\le 2qu(1+3H_0/2)/[7(2u+q+1)]\le1/8$.
As $3q-1<1$ this proves the claimed bound.
In \eqref{s-rat}, $3q+1-3H_0\ge2-2H_0\ge3/2$.
The first summand is at most
$\sqrt{H_0}/(H_0+1/6)^{3/2}\le4/\sqrt3$.
Now $D_1\le(4/5)(3/5)$, $D_3=0$, and \eqref{s-threecosts}
follows.

\paragraph{Case $q\ge1$.}
Here $D_1\le6/5$.
Use $a e^{-(q-1)\ell}\le u+q\ell$ and
$a/d(a)\le(1+2q\ell)/(2q-1)$.
Since $qt_0(u+q\ell)\le(3/5)(1+6q\ell/5)$,
\eqref{s-D2} gives
\begin{equation}\label{s-highD}
 D_2\le\frac{18}{25(q+2)}\left(\frac1{2q-1}+\frac12\right)
 \sup_{s\ge0}(1+4qs/3)^3 e^{-4s}
 =\frac{18}{25(q+2)}\left(\frac1{2q-1}+\frac12\right)
 q^3 e^{3/q-3}.
\end{equation}
In combining the factors use $4q/(2q+1)\le4q/3$.
The prefactor decreases and $q^3 e^{3/q-3}$ increases.
Using opposite endpoints on $[1,3/2]$, $[3/2,2]$, $[2,3]$
gives $D_2\le0.45,0.38,0.55$, respectively.
By \eqref{s-D3} the corresponding bounds on $D_3$ are
$1/4+3(q-1)/4$, $3/5$, $3/4$. Each sum in \eqref{s-threecosts}
is strictly below $1+q$.
Finally for $q\ge3$ use
$a e^{-(q-1)\ell}\le u+q/(q-1)$ and $a/d(a)\le1/(q-1)$
in \eqref{s-D2}. Then
$D_2\le2(3/5+(18/25)(3/2))^2/5<1.13$ and $D_3\le1$.
This completes the corner proof and hence Theorem~\ref{s-four}.

\section{A low-confidence solution in every higher dimension}\label{low-section}

There is also a uniform region at the other end of the odds
range. It includes thresholds up to $1/(n-1)$ for $n\ge8$.
Here the leader slope never meets the runner slope before exit.

\begin{theorem}\label{s-low}
Let $n\ge5$ and $\theta=\min(1,(n-4)/4)$. If
\[
           \frac1n<b\le\frac1{n-\theta},
\]
always following a leader is optimal for every prior with $n$
positive entries. In continuation the minimum is
$(H_L-G)/S$ with \eqref{s-hl}.
\end{theorem}

\begin{proof}
We have $1/(n-1)<q\le1/(n-1-\theta)\le4/15$.
On any cap write $r=s/T$ and $\kappa=(2q+1)h-1$. Then
\[
      0<D/s=q/r-1\le\theta q,\qquad
      1/(n-1)\le r<q .
\]
First consider the cap path ending at $(u,u,z_4,\ldots,z_n)$
in normalized coordinates. Until its endpoint $h\ge2$.
For $W=s^2L$, \eqref{s-Lode} reads
\[
 D W'+(\kappa-2D/s)W=(1+r)^2(1-hr)T\le T\le1+u .
\]
Thus $u^2\lambda\le(1+u)/(1+(4-2\theta)q)$.
Since $u<U\le(4-2\theta)q$ and $J(u)\ge1/(2qu^2)$,
\begin{equation}\label{s-smallgap}
 \frac{P(u)}{J(u)}
 \le \frac{2q}{1+(4-2\theta)q}\le\frac8{29}.
\end{equation}
Indeed subtract $u/(1+u)$ from the bound for $u^2\lambda$.
The last inequality follows by taking $n=5,6,7$ separately
and using $q\le1/6$ thereafter.

For $u\le v<U$ use $I(v)=((U-u)/(U-v))^{2q/(1-q)}$.
The exponent is strictly below one. Since
$-J'(v)\le 2J(u)/u$ and $d(u)/u\le\theta q$,
\[
  \int_u^U I(v)(-J'(v))\,dv
       \le J(u)\frac{2\theta q}{1-3q}\le\frac23 J(u).
\]
The last step uses $4\theta\le n-4$.
Now $(I(P-J))'=-I J'$ and $8/29+2/3<1$, so $P<J$
and $P'>0$ throughout. Also $P<Q$: otherwise the increasing
$P$ would exceed the decreasing $Q$ somewhere and eventually
exceed $J$, as $Q(U-)=J(U)$. This proves the leading signs
of \eqref{s-table} using only its first row.

It remains to propagate the other curvatures along the caps.
For $h\ge2$ let $V_0=s^2L'$ and write the right side of
\eqref{s-Lode} as $F_s=(1+r)^2(T-hs)/s^2$. Within each stage
$F_s'\ge-2F_s/s$, since $T-hs$ is constant and $r$ increases.
Differentiation gives
\[
 D V_0'+((3q+1)h-2q/r)V_0=s^2 F_s'\ge-2/r .
\]
The coefficient is at least $4q$ and $1/r\le(1+q)/q$.
The initial derivative is nonnegative, and at releases
$L'$ can only jump upwards since $F_s$ increases and $\kappa$
decreases. Hence $-q V_0\le(1+q)/(2q)$.

For a fixed released target $z$, let $B_j=\partial_j L$.
Writing $A_0=(1+r)^2/s$, differentiation of \eqref{s-cap}
gives
\[
 D B_j=-A_0-qL-(q+1)K_j,\qquad
 D B_j'+\kappa B_j=-A_0'-q L'.
\]
Here $K_j'=hB_j$. At release $K_j=L$, so $B_j<0$.
It is continuous at subsequent joins by the first identity.
Since $-s^2 A_0'=1+(2h-1)r^2+2hr^3\le1+2q(1+q)$,
\[
 s^2(-A_0'-qL')\le1+2q(1+q)+\frac{1+q}{2q}
       \le\kappa\,\frac{1+q}{2q}.
\]
Thus $B_j\le(1+q)/(2qz^2)$ since $s\ge z$, and the same
bound holds for $r_j=B_j-1/T^2$.

On the final stage $h=1$ the same bound on $r_j$ follows
from \eqref{s-rprop} and $qP'\ge q^2|Q'|\ge(1-q)/T^2$.
Indeed the flow estimate before Section~\ref{four-square} still applies.
For the last inequality here, $1-q<q/v$ and
$(1+q)(1+1/v)^2\ge1+(1-q)/2+3/(2v)$ since $v<4/11$
(with the endpoint interpreted by continuity).
Equation \eqref{s-M} now propagates nonnegativity in all stages.
The prefix argument, \eqref{s-hl} and \eqref{s-verify} prove the
claim with the same leader construction.
\end{proof}

\section{An exact high-confidence solution in every dimension}
\label{highsec}

We return to the notation of Section~3. For an explicit
finite-dimensional bound we start the slope computation at
a ratio of one and control the error uniformly in the tail.
This also gives the fixed-dimensional threshold asymptotics.
We prove Theorem~\ref{high}. Constants in $O_n$ are independent
of the positive weights and of $q\ge2$ unless a larger lower
bound on $q$ is stated. The key issue is uniformity when some
cells have arbitrarily small probabilities.

\subsection{The extension along a leader}

Use ordered weights $(X,v)$ with $v=(Y,z_3,\ldots,z_n)$,
$T=\sum v_i$ and $S=X+T$. Set
\[
  \psi(s)=\int_{1/n}^s\frac{s-r}{r^2(1-r)^2}\,dr,\qquad
  f_*(u)=\psi'\left(\frac{u}{1+u}\right).
\]
In particular $f_*(1/(n-1))=0$ and $f_*'(u)=(1+u)^2/u^2$.
A candidate affine in the leader and matching the boundary is
\begin{equation}\label{HL}
 H_L(X,v)=G(X,v)+S[\psi(b)-\psi(X/S)]
                           +(X-qT)\,\frac{K(v)}{q+1}.
\end{equation}
Indeed the $XX$ derivatives of $G$ and $S\psi(X/S)$ coincide.
We construct a symmetric degree-zero function $K$ so the
first derivatives match on all tie faces. At $X=Y$, equality
of the derivatives in those two slots requires
\begin{equation}\label{Ktie}
 K(v)+\frac{qT-Y}{q+1}\,K_Y(v)=f_*(Y/T).
\end{equation}

The construction starts with all $n-1$ entries of $v$ at their
minimum. Raise the tied largest entries together to their
prescribed levels, leaving an entry behind when its level is
reached. Equivalently move along $(\min(v_i,A))_i$ as $A$
increases. Initialize $K=0$. On a piece with $h$ capped
coordinates equal to $A$ and the remaining coordinates fixed,
use the scalar equation
\begin{equation}\label{cap}
 \frac{dK}{d\log A}=L_h\,[f_*(A/T)-K],\qquad
 T=hA+\sum_{\rm fixed}v_i,\qquad
 L_h=\frac{h(q+1)A}{qT-A}.
\end{equation}
There are at most $n-2$ nontrivial intervals. Holding all
coordinates tied gives the same initial value at every scale.
The equation is invariant under common scaling.

\begin{lemma}\label{Kbound}
The function $K$ satisfies \eqref{Ktie} and is $C^2$ on the
positive orthant. In log coordinates all derivatives through
order two, including the value itself, are bounded by constants
depending only on $n$.
\end{lemma}
\begin{proof}
On each ordered chamber, including its faces, dependence on
the log coordinates is smooth by the scalar flow. On the capped
path $1/(n-1)\le A/T\le1$, and $L_h$ is bounded above and
bounded below by a positive constant depending only on $n$.
The coefficients and their log derivatives through order two
are uniformly bounded. This follows by dividing the denominators
by $qT$ and differentiating the ratios. In particular very small
fixed coordinates create no large log derivatives.

Here are details on uniformity over long intervals. In the log
variable $s$ a step has form $K'=-LK+F$. Its solution propagates
initial data by $\exp(-\int L)$, and a forcing bounded by $C$
contributes at most $C/\inf L$. The solution is bounded. A
derivative in a fixed log coordinate solves the same equation
with forcing $F_j-L_j K$. Second derivatives have additional
bounded terms involving first derivatives. Moving a lower
endpoint contributes the initial derivative minus the initial
velocity times the derivative of that endpoint. The velocity,
its parameter derivatives and the derivative in $s$ are bounded
by the same equation. Each endpoint is itself a log coordinate.
This proves the bounds by induction through the finitely many
steps, also for derivatives at the upper endpoint.

For matching, denote the function for $h$ tied maxima by
$K_h(A,v_{h+1},\ldots)$ in an ordering local to this proof.
At $A=v_{h+1}$ it agrees with $K_{h+1}$ by construction.
Writing $D=(q+1)(f_*(A/T)-K)/(qT-A)$, its $A$ derivative
there is $hD$ by \eqref{cap}. Differentiating the matching
identity along the face gives
$\partial_{v_{h+1}}K_h=(h+1)D-hD=D$.
In particular for $h=1$ the first two derivatives agree
in the sense of equal first partials in the two tied slots.
For ties among coordinates left behind, this equality persists
through later flows. Indeed their difference satisfies the
homogeneous equation since the coefficients depend on fixed
entries through their sum. More explicitly, on releasing a
cap of size $h$ from an $(h+1)$-fold tie, derivatives in the
other fixed tied entries equal their derivatives in the
$(h+1)$-cap initial data. At a multiple tie these equal $D$
by the same calculation, inducting down from the full tie.
Thus normal first derivatives vanish on every reflection face.
Tangential differentiation makes the mixed normal-tangential
second derivatives vanish as well. The chamber Hessians match
under adjacent transpositions, including their intersections.
This proves the lemma, with \eqref{Ktie} from the final step.
\end{proof}

The same reflection argument using \eqref{Ktie} makes $H_L$
a $C^2$ symmetric function of all weights. Its formula extends
smoothly within each ordered chamber beyond the confidence
boundary. For $j$ in the tail $v$, differentiation gives
\begin{equation}\label{mixedK}
       (H_L)_{Xj}=\frac1T-\frac1{v_j}+\frac{K_j}{q+1}.
\end{equation}
This identity also follows from
$G_{Xj}=-1/X-1/v_j$ and
$(S\psi(X/S))_{Xj}=-1/X-1/T$.

\begin{lemma}\label{lowercells}
For sufficiently large $q$ depending only on $n$, if $c$ is
any weight outside the leading two, then
\[
              c^2 (H_L)_{cc}\ \ge\ (X-c)/2 .
\]
The same bound holds for the second weight if $Y\le R$.
\end{lemma}
\begin{proof}
Decrease the tied leading prefix in stages until its level
reaches $c$. If $h$ leading weights are tied at $A>c$, the
derivative of $H_L$ along this move, taken in the increasing
direction, is $h(H_L)_X$ by symmetry. Differentiating twice
in the target coordinate and using \eqref{mixedK} gives
\[
     \frac{d}{dA}\big[c^2 (H_L)_{cc}\big]
        =h\left(1-\frac{c^2}{T^2}+
                      \frac{c^2 K_{cc}}{q+1}\right).
\]
Here $T$ excludes one copy of $A$ and includes the target.
One-sided chamber derivatives suffice, or integrate the first
identity on a fixed stage before differentiating in $c$.
Until the target is reached, $c/T\le1/2$. This holds on the
first stage by hypothesis and on successive stages because
$T$ then contains another copy of $A$. By Lemma~\ref{Kbound}
the last term is $O_n(1/q)$. At the final tie the required
curvature is zero since the target is now a leader. Integrating
and using continuity gives the bound.
\end{proof}

\subsection{One tail parameter determines the switching thresholds}

Normalize $R=1$ for now. Hold the vector $w$ of the remaining
weights fixed, of sum one. For $y\ge1$ define the affine
correction
\[
     E_w(x,y)=G(x,y,w)-G(x,y,1).
\]
Here $G$ is always evaluated in its indicated dimension.
The terms involving $\log x$ and $\log y$ cancel.
Subtract $E_w$ from $H_L$ on this slice. The resulting function
is affine in $x$, symmetric at the leading tie, and has boundary
data $g(y)$ from Section~3. It therefore has the first form
in \eqref{H3}, with slope $k_w$ satisfying \eqref{matchL} and
\begin{equation}\label{tailP}
 dP_w'=2q(J-P_w),\qquad P_w=k_w',\qquad
 P_w(1)=-\frac12+\frac{K_Y(1,w)}{q+1}.
\end{equation}
The initial value follows from \eqref{mixedK} because $E_w$
has zero mixed derivative. The key reduction is that all
dependence of this scalar problem on $w$ enters through one
number. For large $q$, $P_w(1)=-1/2+O_n(1/q)<0$. The argument
of Lemma~\ref{cross} gives exactly one crossing $a=a_n(q,w)$
with the same $Q$ as before. Set $B=t(a)$.

\paragraph{The candidate.}
If $Y\le aR$ use $H_L$ in \eqref{HL}. Otherwise, at $R=1$,
use \eqref{H3} plus $E_w$, with $a,B,k_w$ in place of
$a_3,B_3,k$, and $m=Q(a)$. For general $R$, scale by
\begin{equation}\label{hscale}
       H(cz)=cH(z)+(2-n)cS(z)\log c.
\end{equation}
The proposed mean time is $(H-G)/S$. Thus in the middle and
runner-up regions one may simply use \eqref{answer3} with the
new thresholds. The unmodified $H_L$ covers $y<1$ as well.
At fixed $w$ the computations of Section~3 match both leading
partials. The tail partials then match by differentiation along
the moving interfaces. In this calculation the threshold is
smooth even at tail ties. Indeed \eqref{Ktie} expresses $K_Y(1,w)$
through $K(1,w)$, which is $C^2$, and the scalar crossing is
transverse. The middle and runner-up regions have $Y>R$, so
there are no ties with a lower cell there.

\subsection{The location of the switch}

In fact the constant factor in \eqref{highas} has a tail formula.
For the vector $(1,w)$ define
\[
  T(s)=s+\sum_{j\ge3}\min(s,w_j),\qquad
  D(w)=\frac14\int_0^1
         [f_*(1/2)-f_*(s/T(s))]\,dT(s).
\]
It is nonnegative because $T(s)\ge2s$. For three cells it
vanishes. For more than three positive cells it is strictly
positive. We claim, uniformly over $w$,
\begin{equation}\label{factor}
 \log a_n(q,w)=\frac{q-1}{2}\log 2+
                     \frac{\log 2-1}{4}-D(w)+O_n(q^{-1}).
\end{equation}

First replace $L_h$ in \eqref{cap} by its limit $hA/T$. The
difference is $O_n(1/q)$ uniformly. The stable scalar equation,
using the same bounded-forcing estimate as in Lemma~\ref{Kbound},
changes $K$ by $O_n(1/q)$ over the entire capped path. The
limiting equation is $d(TK)=f_*(s/T(s))\,dT(s)$.
Since $T(1)=2$, \eqref{Ktie} gives
$K_Y(1,w)=D(w)+O_n(1/q)$.

Write $\gamma=2/(q-1)$ and $c=1+\gamma/2$. Integrating
\eqref{tailP} up to the crossing gives
\begin{align}
 (a+c)^{2+\gamma} Q(a)
   &=(1+c)^{2+\gamma}P_w(1)+a^\gamma-1+
                                     \int_1^a B_\gamma(v)\,dv ,
 \label{power}\\
 B_\gamma(v)
   &=\left(\frac{\gamma}{v}+\frac{1+\gamma}{v^2}\right)
                 \frac{(v+c)^{1+\gamma}}{v+1}
                    -\gamma v^{\gamma-1}. \notag
\end{align}
For $0\le\gamma\le1/4$, $B_\gamma$ and its first two derivatives
in $\gamma$ are bounded by $C v^{-7/4}(1+\log^2 v)$ on
$[1,\infty)$. Factor $v^\gamma$ and use
$(1+c/v)^{1+\gamma}/(1+1/v)=1+O(1/v)$, with derivatives of
the remainder also $O(1/v)$. At zero the integrand is $v^{-2}$
and its derivative is
$v^{-2}(1+\log(v+1)+1/[2(v+1)])$. Thus
\begin{equation}\label{Bint}
 \int_1^\infty B_\gamma(v)\,dv
       =1+\tfrac32(1+\log 2)\gamma+O(\gamma^2).
\end{equation}

The crossing tends to infinity uniformly. Otherwise a bounded
subsequence in \eqref{power} would have a negative right side
in the limit. Also $J(v)\le C(1/q+1/v)/v^2$. The integral
\eqref{J} with $d(v)=(q-1)(v+c)$ implies
\[
  0<Q(v)\le C\gamma(1/q+1/v)/v^2
\]
by integrating the kernel
$\gamma(v+c)^\gamma(s+c)^{-1-\gamma}$ against that bound.
Consequently \eqref{power} first gives $a^\gamma=2+o_n(1)$.
The omitted integral beyond $a$ is now exponentially small and
the left side of \eqref{power} is $O_n(\gamma^2)$.
Substitute \eqref{Bint} and
$P_w(1)=-1/2+\gamma D(w)/2+O_n(\gamma^2)$ back into
\eqref{power}. This yields
\[
        a^\gamma=2+\gamma\big[(\log 2-1)/2-2D(w)\big]
                            +O_n(\gamma^2).
\]
Taking logarithms proves \eqref{factor}.

We also need a derivative bound for the moving junction.
Let $A(z_3,\ldots,z_n)=R\,a_n(q,w)$. For an individual tail
coordinate $z_j$,
\begin{equation}\label{ader}
         |z_j\partial_j A|\le C_n A.
\end{equation}
Indeed, by \eqref{Ktie} and Lemma~\ref{Kbound}, the log-coordinate
derivatives of $P_w(1)$ after normalization are $O_n(1/q)$.
At fixed $v=a$ variations of the initial datum propagate by
$((1+c)/(a+c))^{2+\gamma}$, giving $O_n(1/(qa^2))$ for
the resulting derivative of $P_w(a)$ with the argument held
fixed. On the other hand
\[
        P_w'(a)-Q'(a)=\frac{2(q+1)(J(a)-Q(a))}{d(a)}
                        \ \ge\ \frac{c_0}{q a^3}
\]
for a numerical $c_0>0$ and all sufficiently large $q$, by
the bounds just obtained and the formula for $J$. Implicit
differentiation and rescaling give \eqref{ader}. This argument
does not differentiate an asymptotic remainder.

\subsection{Verifying all directions across a moving square}

In the leader part, Lemma~\ref{lowercells} treats every lower
coordinate other than a possibly dominant second. For $y\ge1$
the curvature in that second coordinate follows from
$(x-y)P_w'(y)\ge0$ at $R=1$. The runner-up piece at $R=1$
equals the corresponding expression in \eqref{H3} plus $E_w$.
Even if its switch occurs earlier than the three-cell switch,
the runner-up formula is separately convex there. Indeed
\eqref{table} and \eqref{third} use only $Q>0$, $Q'<0$ for
that piece. For a lower coordinate, before normalization, its
curvature is
\[
             S(1/z_j^2-1/R^2)+(\mathcal H_R)_{RR}(X,Y,R),
\]
where $\mathcal H_R$ here denotes the lifted three-cell
runner-up expression. This follows by subtracting the grouped
primitive and adding the individual one. Both terms are
nonnegative.

The key check is inside the middle square. For fixed lower
weights $H_M$, the middle formula, is a bilinear polynomial
in $X,Y$ (allowing constant and linear terms). Its coefficients
include the scaling and affine corrections. The same holds for
$z_j^2(H_M)_{jj}$, so it suffices to check the four corners.
At a smooth interface $Y=A$ the difference of the two extensions
and of their gradients vanishes. The Hessian difference is
therefore a scalar multiple of the outer product of the normal
to $Y-A=0$ with itself, since it kills all tangent vectors.
In particular along that side,
\begin{equation}\label{corner}
 z_j^2(H_M)_{jj}
      =z_j^2(H_L)_{jj}-(H_L)_{YY}(z_j\partial_j A)^2.
\end{equation}
The statement extends to the corner by one-sided limits.
At $(A,A)$ the subtracted term vanishes by \eqref{table}.
At the opposite diagonal corner $(RB,RB)$ the same comparison
with the runner-up piece across $X=RB$ gives zero subtraction
because its $XX$ curvature there is zero.

At $(RB,A)$ normalize $R=1$. The cost of the subtraction
in \eqref{corner} is bounded by
\[
       d(a)P_w'(a)\, C_n^2 a^2
           \le 2q J(a) C_n^2 a^2=O_n(1),
\]
using \eqref{ader} and \eqref{factor}. The positive term is at
least $(B-z_j)/2$ by Lemma~\ref{lowercells}, which diverges
uniformly. The fourth corner follows by symmetry. Thus the
lower curvatures are positive throughout the square for
sufficiently large $q$. Both leading curvatures vanish there.
This corner comparison is needed because differentiating a
solution on a fixed two-dimensional slice alone gives no control
of variations in the remaining cells.

The matched function is locally $C^{1,1}$. On compact interior
sets its gradient is a continuous selection of finitely many
smooth gradients with bounded derivatives, hence locally
Lipschitz by restriction to lines. The piecewise curvature
inequalities give distributional separate convexity, hence
ordinary separate convexity by convolution. The quotient
$(H-G)/S$ is bounded for each fixed $n,q$. In the leader part
this follows from \eqref{HL}. In the other parts the affine
correction cancels, the middle ratios stay in a bounded set
by \eqref{factor}, and the runner-up bound of Section~3
applies. At confidence exit the quotient is zero.

\paragraph{Attainment and the leader criterion.}
The leader construction of Section~\ref{attain} applies to any
number of cells by successively merging tied leaders as their
common floor decreases \cite{ERZ}. While $Y>R$, the tail is
fixed and the second weight cannot increase. Once $Y\le R$
it stays so. Indeed until another tie the other weights remain
fixed while the second weight can only fall, and with three
or more cells at the floor at least one further copy of the
second weight is always present. Consequently the entire
closed leader region is invariant up to exit. There $H_L$
has zero curvature in each played direction. In the runner-up
region $X$ cannot decrease, the tail stays fixed and the second
cannot drop below $A$ before exit. In the middle use one
fixed label to reach a side. These arguments only require the
smooth outer extensions along the corresponding paths and the
bilinear formula up to a side. The same bounded stopped
verification as in Section~\ref{attain} gives finite mean and
optimality. This proves the claimed value.

Finally suppose $y>a$. Under the leader policy there is
positive probability of spending positive time in $x>B$
with a strict leader before exit. From a unique leader this
follows by increasing its weight to a point below $t(y)$ but
above $B$, before falling to the second. If the two leaders
start tied, their common floor may be kept arbitrarily close
to its starting level while the leading excursion rises to a
prescribed interior level. This event has positive probability
by the running-minimum representation in \cite[Theorem~1]{ERZ}
and Brownian support on a finite interval. On a smaller open
subregion the leader curvature is strictly positive by
\eqref{table}. The verification inequality is then strict
(localize in that subregion, using nonnegative drift elsewhere).
This proves necessity and completes Theorem~\ref{high}.
The same argument gives the leader criterion $y\le a_3(q)$
for all $q>1/2$ in three dimensions.

\subsection{An explicit sufficient range}\label{explicit}

We record constants to make the theorem usable without an
unspecified asymptotic cutoff. Take $q\ge100n$, hence $q\ge300$.
The following bounds hold globally in $v$, writing
$D_j=\partial/\partial\log v_j$:
\begin{equation}\label{logconstants}
       |D_j K|\le4n,\qquad |D_j^2 K|\le17n,\qquad
       v_j^2 |K_{jj}|\le21n .
\end{equation}
Here are details. In \eqref{cap} write $s=\log A$, $L=L_h$,
$u=A/T$, $F=f_*(u)$. Then $0\le K,F\le2n$ since
$f_*(1)=n-1-1/(n-1)+2\log(n-1)\le2n$.
One has $L\le1.02$, $|L_s|\le L$, $|F_s|\le2n$.
While $v_j$ is fixed, $|D_j L|,|D_j^2 L|\le L$ since the
log derivative of $L$ is $-qv_j/(qT-A)\in[-1,0]$, with
derivative $-r(1-r)$ for $r=qv_j/(qT-A)$.
Also $|D_j F|\le2n$ and $|D_j^2 F|\le3n$ by
$u f_*'(u)=u+2+1/u\le2n$ and
$|u-1/u|\le n$.

It suffices to take distinct inputs and pass to limits.
At the instant a coordinate $v_j$ is left behind, its partial
log derivative at fixed cap height, viewed from the next
interval, is $L_{h+1}(F-K)/(h+1)$ by the matching proof, where
$h+1$ entries were capped just before release. Its absolute
value is at most $2.04n$. Subsequently, writing $D=D_j K$
at fixed cap height, we have
\[
           D_s=-L D+L D_j F+(D_jL)(F-K).
\]
The forcing is bounded by $4n L$, giving $|D|\le4n$ and
$|D_s|\le8.16n$. The derivative of the release value along
the moving release time is bounded by
$1.02(2+2+2.04)n<6.2n$ using the incoming equation.
Subtracting the outgoing $D_s$ therefore bounds the initial
fixed-height second derivative by $14.36n$. Its subsequent
equation has damping $L$ and forcing bounded by
$[3+2(2+4)+2]nL=17nL$. Later switching heights are fixed
when varying this coordinate. For the last, largest coordinate
use $K_s=L(F-K)$ and its $s$ derivative at the upper endpoint,
bounded by $2.04n$ and $6.2n$. This proves \eqref{logconstants}.
In particular the coefficient in the proof of
Lemma~\ref{lowercells} is at least $3/4-21n/(q+1)>1/2$.

At $Y=1$ the initial correction in \eqref{tailP} is
$(f_*(1/2)-K(1,w))/(2q-1)$, bounded in absolute value by
$2n/(2q-1)$. Thus $P_w(1)<-0.48$.
In \eqref{power}, replace the left side by
$(v+c)^{2+\gamma}P_w(v)$ and the upper limits by $v$.
For $1\le v\le q^2$ the full positive integral before the
subtraction defining $B_\gamma$ is bounded above by
\[
  1.09\cdot1.01\,(\gamma\log(q^2)+1+\gamma)<1.3 ,
\]
using $(q^2+c)^\gamma\le1.09$,
$(v+c)/(v+1)\le1.01$ and $\gamma\log(q^2)\le0.08$.
The starting term is below $-1.92$. Thus $a>q^2$.

In the derivative calculation for \eqref{ader}, normalizing
the tail changes the partial log derivative of $K(1,w)$ to
$D_jK+w_jD_1K$ by homogeneity, with slot one here denoting the
entry $1$ in $(1,w)$. The resulting derivative of $P_w(1)$
has absolute value at most $8n/(2q-1)\le5n/q$.
For $v\ge a$ we have
$1/(2qv^2)\le J(v)\le 3/(2qv^2)$ and
$Q(a)\le 4\gamma/(qa^2)$ by direct integration of the kernel
in \eqref{power}'s notation. In particular the derivative
gap at the crossing is at least $1/(8qa^3)$.
The propagation factor is at most $9/a^2$, so
$|z_j\partial_j A|\le (1+360n)A\le400n A$.
Finally the negative correction in \eqref{corner} at $(B,a)$
is at most $3(400n)^2$, while the positive term is at least
$(B-1)/2>q^3/2$. This proves all required estimates for
$q\ge100n$. The constants here have been rounded outwards.

\section{Growing dimension and the need for a third choice}

We now sharpen the sufficient range of Section~\ref{highsec}
in the growing-dimensional limit. We use the construction and
notation of Section~\ref{policy-general} to prove Theorem~\ref{s-large}. Throughout this section
$q\to\infty$ with $q/n$ bounded away from zero. All error
estimates are uniform in the indicated weights. Use $R=1$,
$u=z_3$, $w=1-u$, $m_0=n-3$. In this section $w$ without
a subscript denotes the mass below third place.

\subsection{Two estimates for the capped flow}

On a cap path ending at a maximum $v\ge u$ in the list
$(v,u,z_4,\ldots,z_n)$, the integrating factor in \eqref{s-cap}
gives
\begin{equation}\label{s-capint}
 D(v)L(v)=\int_0^v
 \exp\left(-\int_s^v\frac{(q+1)h(r)}{D(r)}\,dr\right)
 (1+s/T(s))^2\frac{T(s)-h(s)s}{s^2}\,ds .
\end{equation}
The integrand is zero below the smallest entry.
The exponential is at most $T(s)/T(v)$, since $T'=h$
and $D\le qT$. Also $T(s)\le w+2s$ and
$T(s)-h(s)s=\sum_{v_i<s}v_i$. Thus
\begin{equation}\label{s-Lbound}
 (q-1)(1+v)^2 L(v)
 \le (n-2)w+5\log((n-2)v).
\end{equation}
Indeed $T(s)(1+s/T(s))^2\le w+5s$. Each entry other
than the designated maximum contributes at most
$w+5v_i\log(v/v_i)$ after integration from $v_i$ to $v$.
Their sum is one and their entropy is at most $\log(n-2)$.
For fixed $v\ge u>0$, $u<1$, and $m_0$ equal entries $w/m_0$
below third, if $q/n\to c>0$ then
\begin{equation}\label{s-equal}
               L(v)\longrightarrow \frac{w}{c(1+v)^2}.
\end{equation}
For a matching lower bound restrict \eqref{s-capint} to
$[w/m_0,u]$. There $T(s)=w+2s$ and the exponential equals
$T(s)/T(v)$ times $1+O(1/q)$ uniformly, since $T(s)\ge w$
and the difference of the two exponents is bounded by
$2\log(T(v)/w)/(q-1)$. The integral of $w^2/s^2$ on this
interval is $m_0 w-O(1)$.

We will also need individual partials. For a released entry
of weight $z$, let $e_j=K_j-L$ along the cap path. At release
$e_j=0$. Differentiating \eqref{s-cap} and subtracting \eqref{s-Lode}
gives
\begin{equation}\label{s-ej}
 D e_j'+h(q+1)e_j=-(1+s/T)^2 T/s^2-L .
\end{equation}
From \eqref{s-cap}, $0\le L\le C_1 n/((q-1)T)$ since
$f(1)-f(1/(n-1))=O(n)$. The same exponential bound now gives
\begin{equation}\label{s-eg}
 0\le-z e_j(v)\le
 \frac{C_2(1+\log_+ v)}{(q-1)(1+v)} .
\end{equation}
In detail the numerator is bounded by a constant times
$z\int_z^v[(1+s)/s^2+1/s]ds$ since $s\le T(s)\le1+s$
and $z\le1$. This bound applies also at intermediate stages
by renormalizing the sum outside one maximum to one.

\subsection{The constrained optimum and the leader region}

At $v=u$, \eqref{s-Lbound} gives
\[
 u(1+u)\lambda\le
 \frac{n}{q-1}\frac{u(1-u)}{1+u}
       + O(\log n/q).
\]
The maximum of the fraction is $c_0$ at $u=\sqrt2-1$.
For $q/n\ge c_0+\eta$, $P(u)<0<Q(u)$ uniformly for large
$n$. The verification in Section~\ref{move-verify} proves part 1.

In this range the remaining curvatures of $H_L$ are nonnegative
away from leading ties. Indeed at any cap with target $z$
below the cap level $s$,
\begin{equation}\label{s-rform}
 r_j=-\frac1{T^2}-
 \frac{(1+s/T)^2/s+q L+(q+1)K_j}{D}.
\end{equation}
This follows from \eqref{s-mixed} and \eqref{s-cap}. Since
$K_j=L+e_j$, \eqref{s-eg} gives $z^2 r_j\le O(1/q)$.
For a lower target $z/T\le1/2$. Thus the right side of
\eqref{s-M} is positive. Integrating from release and then
lowering the leading prefix as above proves the claim of
nonnegativity. The second direction in the leader region
already has its sign from \eqref{s-table}.

\subsection{The curvature at the critical corner}

For $q\ge2$,
\begin{equation}\label{s-Qlarge}
 Q(v)\le J(v)/q,\qquad
 C=\frac{1+2a/q}{a^2 T_a}\big(1+O(1/q)\big).
\end{equation}
To see the first bound, take the increasing flow
$d v_s/ds=d(v_s)$, $v_0=v$. Then
$Q(v)=\int_0^\infty 2e^{-2s}J(v_s)ds$,
$v_s\ge v e^{(q-1)s}$ and $v^2J(v)$ is nonincreasing.
At the crossing, $L(a)=Q(a)+1/(aT_a)$. Consequently
\eqref{s-Lbound} implies
\begin{equation}\label{s-aineq}
   \frac{q-1}{n}(1+1/a)
    \le 1-u+\frac5n\log((n-2)a).
\end{equation}
In particular $a$ stays bounded away from zero.

We claim the uniform corner expansion
\begin{equation}\label{s-limitcorner}
 \frac{z^2}{q T_a}(H_M)_{jj}(B,a)
   =1-\frac{z^2(1+2/a)}{1+2a/q}+o(1).
\end{equation}
The derivative in the physical weights is important here.
At $Y=A$ the equation is $k^\circ_Y=Q(Y/R)/R$.
Differentiating it before normalization and then setting $R=1$
gives, with $D=d(a)$,
\[
 A_j=\frac{a}{q+1}-\frac{D(r_j+Q(a))}{(q+1)C}.
\]
Substitute \eqref{s-rform} and $K_j=L+e_j$ at $s=a$ to obtain
\begin{align}
 C(1+A_j)
 &= C(1+a/(q+1))+\frac1a+\frac1{aT_a}
        +\frac2{(q+1)T_a} \notag\\
 &\quad+\left(1-\frac{(q-1)a}{q+1}\right)Q(a)+e_j(a).
 \label{s-Aexact}
\end{align}
For bounded $a$, \eqref{s-eg} and \eqref{s-Qlarge} yield
$z(1+A_j)=z T_a^2+o(1)$, using $C\sim1/(a^2 T_a)$.
Inserting in \eqref{s-corner} proves \eqref{s-limitcorner} in
this case.

For $a\to\infty$ put $D_*=1+2a/q$. Multiply \eqref{s-Aexact}
by $az/\sqrt{D_*}$. The term $1/a$ contributes
$z/\sqrt{D_*}$. All others are $o(1)$. In fact the first
term is $O(D_*^{3/2}/a^2)$, the term containing $Q$ is
$O(\sqrt{D_*}/(qa))$ and the error from \eqref{s-eg} is
$O((1+\log a)/(q\sqrt{D_*}))$, tending uniformly to zero
by splitting at $a=q$. Thus
$z^2 C(1+A_j)^2/T_a=z^2/D_*+o(1)$ and $CT_a=o(1)$.
Also $aQ(a)=o(1)$. This proves \eqref{s-limitcorner} along
all sequences, including exponentially large thresholds.

\subsection{Optimizing the loss and giving the counterexamples}

For $a>q^2$ the subtracted fraction in \eqref{s-limitcorner}
is $o(1)$. Otherwise \eqref{s-aineq} gives
\[
  1+1/a\le(1-u)n/q+o(1).
\]
Here $(\log n+\log q)/q=o(1)$ even for unbounded $q/n$.
For $q/n\ge c_*+\eta$ choose a fixed $c'\in(c_*,1)$
below $c_*+\eta$. Since $z\le u$, the subtracted fraction
is at most
\[
 u^2\left(\frac{2(1-u)}{c'}-1\right)+o(1)
 \ \le\ \frac{(2-c')^3}{27c'}+o(1)<1 .
\]
The maximum is at $u=(2-c')/3$. The corner is positive,
so all permitted and omitted curvatures are nonnegative.
This proves part 2.

For $q/n\to c\in(c_0,c_*)$ take
\begin{equation}\label{s-family}
 u=(2-c)/3,\qquad w=1-u,\qquad
 (z_3,z_4,\ldots,z_n)=(u,w/m_0,\ldots,w/m_0).
\end{equation}
Here $w>c$. By \eqref{s-equal} and \eqref{s-Qlarge}, at each
fixed $v\ge u$ the difference $P(v)-Q(v)$ tends to
\[
                \frac{w}{c(1+v)^2}-\frac1{v(1+v)} .
\]
It changes from negative to positive at $a_\infty=c/(w-c)>u$,
where the last inequality follows from $c>c_0$.
Bracketing the unique crossing proves $a\to a_\infty$.
For $j=3$ the limit in \eqref{s-limitcorner} is therefore
\[
                1-\frac{(2-c)^3}{27c}<0.
\]
Take $X=B-\delta$, $Y=a+\delta$ with sufficiently small
$\delta>0$ for the given $n$, then normalize the full vector.
This is inside the square, with a unique third and negative
third curvature. The inequality persists on a neighborhood,
including perturbations separating the lower ties.
The short experiment following \eqref{s-verify} proves part 3.
Letting $c$ increase to $c_*$ and $\eta$ decrease to zero
gives the leading term of the supremum.

\subsection{The logarithmic correction}

Write $q_n^{\rm bad}$ for the supremum in Theorem~\ref{s-large}.
In fact
\begin{equation}\label{s-logcorr}
        q_n^{\rm bad}=c_*(n+4\log n)+O(1).
\end{equation}
We include the argument since the correction depends on how
the small cells are distributed.

First restrict $q/n$ to a compact neighborhood of $c_*$
inside $(c_0,1)$, and $v\ge u$ to a compact subinterval
of $(0,\infty)$. Put $N=n+4\log n$. Uniformly,
\begin{equation}\label{s-sharp}
       q(1+v)^2 L(v)\le wN+O(1).
\end{equation}
In the proof of \eqref{s-Lbound} keep the expression
$T(s)+2s+s^2/T(s)$. The last term contributes at most $v$
since $(T-hs)/T\le1$. For the others use $T(s)+2s\le w+4s$.
The sum of $v_i\log(v/v_i)$ over the $m_0$ smallest
entries is at most $w\log(m_0 v/w)$, and
$u\log(v/u)=O(1)$. Replacing $q-1$ by $q$ costs $O(1)$.
For fixed $u\in(0,1)$ and equal entries below $u$, equality
holds up to $O(1)$ uniformly in these $v$. Indeed on the
two-cap interval the terms $w+4s$ contribute
\[
  \int_{w/m_0}^u \frac{w(w+4s)}{s^2}\,ds
       =m_0 w+4w\log m_0+O(1),
\]
and the integrating-factor error from \eqref{s-equal} costs
only $O(1)$.

For an upper bound it suffices to consider sequences of failures
with $q/n\to c_*$. Earlier estimates show that a negative
corner is necessary. Its $a$ stays bounded, for if $a\to\infty$,
either $a>q^2$ or \eqref{s-aineq} forces $u\le1-c_*+o(1)$.
Both contradict the negative sign in \eqref{s-limitcorner}.
On compact $a$ intervals the error in \eqref{s-limitcorner}
is $O(1/n)$ directly from \eqref{s-Aexact}, \eqref{s-eg} and
\eqref{s-Qlarge}. At a crossing \eqref{s-sharp} gives
$1+1/a\le wN/q+O(1/n)$. Thus with $r=q/N$ a negative corner
requires
\[
            1\le \frac{(2-r)^3}{27r}+O(1/n).
\]
The right-hand main term has strictly negative derivative at
$c_*$. This gives $q\le c_* N+O(1)$, by contradiction along
any sequence violating this bound.

Conversely fix $u=(2-c_*)/3$ and equal lower entries.
For $q/n\to c_*$ the crossing stays in a compact interval
by the same bracketing as in \eqref{s-family}. Equality to within
$O(1)$ in \eqref{s-sharp} and $Q(a)=O(1/n)$ give
$1+1/a=wN/q+O(1/n)$. The third corner score in
\eqref{s-limitcorner} is
$1-u^2(2w/r-1)+O(1/n)$, with uniform error for $r$ in a
small fixed neighborhood of $c_*$. Its main term vanishes
at $c_*$ with positive derivative. Taking $q=c_*N-K_0$
for a sufficiently large fixed $K_0$ makes it negative.
This proves \eqref{s-logcorr}.

\subsection{A finite example with a strict sign}

Take $n=100000$, $q=20000$, $u=3/5$ and equal weights
$w/(n-3)$ below third, $w=2/5$. For \emph{all} tails in
this dimension, the bound
$[nc_0+5\log n]/(q-1)<1$ proves $P(u)<0$ by \eqref{s-Lbound}.
The constrained verification therefore applies at this finite $n$.

For the specified tail and $0.995\le v\le1.005$,
\[
                 1.999<(1+v)^2 L(v)<2.004.
\]
For the upper bound use \eqref{s-Lbound}. For the lower bound
use \eqref{s-capint} on the two-cap interval as in \eqref{s-equal},
giving at least
\[
 \frac{m_0w-w^2/u}{q}
       \left(1-\frac{2\log(2.005/w)}{q-1}\right).
\]
On that interval of $v$, \eqref{s-Qlarge} gives $Q(v)<0.00002$.
Comparison with $1+1/v+(1+v)^2Q(v)$ at the two endpoints
places $a$ strictly between them. Hence $0.493<C<0.507$.
From $u$ to $a$ one has $L\le6$ by \eqref{s-Lbound} and
$|e_3(a)|<0.001$ by integrating \eqref{s-ej} with $D\ge(q-1)T$.
It follows from \eqref{s-Aexact} that $C(1+A_3)>C+1.489$.
In particular
\[
 \frac{u^2 C}{T_a}\big[(1+A_3)^2-T_a^2\big]
  >\frac{0.36}{2.005}\left(\frac{1.489^2}{0.507}
             +2(1.489)-0.507(2.005^2-1)\right)>1.04 .
\]
The other terms of \eqref{s-corner}, scaled by $u^2/(qT_a)$,
sum to less than $1.001$. This proves the strict sign without
numerical integration. For orientation, quadrature gives
$a\simeq0.9991611110$, $B\simeq39983.222220$ and a scaled
third curvature near $-0.080443$. The corner itself is on
the exit boundary. Start just inside it as in \eqref{s-family}
and the paragraph following that equation.

\subsection{Propagation to larger dimensions}

The sign argument in the finite example works unchanged for
$q\ge20000$ and $n=\lceil5q\rceil$. Indeed $5q\le n<5q+1$.
In the bounds used there, $n c_0/(q-1)$ is at most
$(5q+1)c_0/(q-1)$, $m_0\ge5q-3$, and
$\log((5q+1)2.005)/(q-1)$ decreases. Even using this larger
logarithm keeps the upper bound below $2.004$.

\begin{lemma}\label{s-embed}
A strict gap at a positive prior on $k$ cells persists in
any larger finite dimension at the same odds, after adding
cells of sufficiently small positive total probability.
\end{lemma}
\begin{proof}
Fix $n>k$. Multiply the old prior by $1-\varepsilon$ and
distribute $\varepsilon$ over the new cells. Conditional on an
old truth, let $S_0$ be the sum of the old weights, whose
initial value is $1-\varepsilon$. Until the old posterior
(normalized by $S_0$) reaches confidence, or a new weight
reaches the old second weight, every top-two policy must play
an old label. No full confidence exit can precede this race.
If the new group reaches second first, its weights have not
yet changed and $(1-b)S_0\le(k-1)\varepsilon$. By the stopped
density $S_0/(1-\varepsilon)$ the probability of this event
under an old truth averaged with the old prior is $O(\varepsilon)$.
One may first restrict the event to bounded times. Continue
in the old problem with a bounded-mean leader policy on this
event. Such a bound follows from \eqref{s-hl} and the leader
construction, which evaluate that policy without using any
convexity of the other directions. Thus the enlarged constrained
mean is at least $(1-\varepsilon)(V_k^{[2]}-O(\varepsilon))$.

For the other direction, run a finite-mean improving old
policy until its old confidence time or a deterministic time
$M$, respecting any earlier full exit. Then use the full
leader policy. Its mean is uniformly bounded for fixed $n,b$
and is $O(b-\max_i p_i)$ in continuation by \eqref{s-hl}.
At an old confidence hit by $M$, the full maximum is at least
$bS_0/(S_0+\varepsilon)$, tending to $b$ or higher under
the old law as $\varepsilon\downarrow0$. The initial experiment
under a new truth costs at most $M$. First take
$\varepsilon\downarrow0$, then $M\to\infty$. Bounded convergence
shows that the limiting upper bound is the improving old mean.
The strict gap therefore persists.
\end{proof}

Consequently every $q\ge20000$ with $n\ge5q$ admits a
counterexample. More generally, there is a constant $K_1$ such
that for all sufficiently large $n$ every
\[
           20000\le q\le c_*(n+4\log n)-K_1
\]
admits a counterexample. To see the remaining range $q>n/5$,
take a subsequence of any alleged exceptions with convergent
$q/n$. Limits in $[1/5,c_*)$ contradict part 3, while the
uniform error bound in the lower-bound proof of \eqref{s-logcorr}
rules out limit $c_*$ for large enough $K_1$.

\section{A finite policy for every prior}\label{compute}

The envelope also gives a two-sided approximation without
smoothness assumptions on a free boundary. Fix a positive prior
$\pi$, a mesh $0<h\le1$ and an integer $m\ge1$. Write
$\Lambda(u)=\log(u/(1-u))$ and
$b_s=\Lambda^{-1}(\Lambda(b)+s)$. Use the finite product grid
\[
  z_i=\pi_i e^{h k_i},\qquad -m\le k_i\le m,\quad k_i\in\mathbb Z .
\]
Mark a node as terminal if any $|k_i|=m$ or if
$\max z_i/S(z)\ge b_{2h}$. For a nonterminal node write
$z^{i\pm}$ for its two neighbors in direction $i$ and use the
interpolation in the \emph{weight}, not in its logarithm:
\[
    I_i H(z)=\frac{e^h}{1+e^h}H(z^{i-})
                       +\frac1{1+e^h}H(z^{i+}).
\]
Solve the linear program
\begin{equation}\label{LP}
 \max\sum_z H(z),\qquad
 H=G_c\ \text{at terminal nodes},\qquad
 H(z)\le I_iH(z)\ \text{at all other nodes for every }i .
\end{equation}
Use $H_h$ for the solution and $D_h=(H_h-G_c)/S$ for its
normalized difference on nodes. At the initial node let
$D=D_h(\pi)$. Compute an action at a nonterminal node by taking
any minimizing $i$ in $I_i H_h$. Observe this cell until its
weight first reaches either neighbor, then repeat. Stop immediately
on reaching the true threshold $b$, including during a step.
If the box edge is reached first, discard the grid and use the
leader probes of Theorem~\ref{envelope} from the actual posterior.

Here are explicit constants, chosen for simplicity. Put
\[
 A=\frac1{2n},\quad
 K=\frac1{2(A/e)^2(1-b_3)^2},\quad M=K/A,\quad
 F=\frac{c_+ M}{c_-},\qquad
 L=2c_+(K+M/A)+n c_+ e^7 .
\]
\begin{theorem}[Finite bounds and a policy]\label{grid}
The program has a unique largest feasible vector, the optimizer
in \eqref{LP}. Its single-cell policy $\mathcal P$ satisfies
\begin{equation}\label{sandwich}
 D-Lh\ \le\ V_c(\pi)\ \le\ {\rm cost}(\mathcal P)
       \ \le\ D+\frac{c_+ M n(F+\sqrt{8F})}{mh}.
\end{equation}
In particular $m=\lceil h^{-2}\rceil$ gives absolute error
$O(h)$ with constants independent of the positive prior. This
gives the exact value as a limit and a finite policy for any
prescribed additive accuracy, at fixed dimension.
\end{theorem}

\begin{proof}
\textit{Interpretation of the program.}
For now ignore the true threshold and use only marked grid
stopping. On a step in direction $i$ the stopped weight is a
bounded reference martingale, so the two reference probabilities
are exactly the weights in $I_i$. Under the mixture, multiply
each by the ratio of terminal to initial totals. The step cost
has conditional expectation
\[
               \frac{I_iG_c(z)-G_c(z)}{S(z)}>0
\]
by \eqref{G}. The constant is positive for every step and has
a positive minimum on the finite nonterminal grid. Every policy
reaches a terminal node in finite expected steps. Indeed under
the mixture the conditional chance of each upward step is at
least $1/(1+e^h)$, and a run of $2mn+1$ upward steps must
reach the edge. Step durations have finite means by \eqref{probe}.
Thus backward iteration with increasing finite horizons converges
to the finite-state optimum, since the geometric tail is uniform
over all choices. Its Bellman equalities, after adding $G_c$ and
multiplying the normalized part by $S$, are exactly equality
with the minimum of the bounds in \eqref{LP}. Conversely every
feasible vector gives a lower bound after normalization, by
iterating the inequalities to the marked exit. Hence the
Bellman vector is largest, and following any minimizing edges
attains its normalized value.

\paragraph{Uniform and near-boundary estimates.}
At any unmarked node probe a leader until the selected posterior
crosses $A$ downwards or $b_{2h}$ upwards at a node, unless the
grid stops earlier. On failure restart. While the same cell is
observed its log odds move by the log weight increment. Thus
without the earlier grid stop the two actual endpoint probabilities
would satisfy
\[
            A/e\le L_0\le A,\qquad b_{2h}\le U_0\le b_{3h}.
\]
Here one can extend the line beyond the box for the estimate.
By \eqref{probe} the mean time per attempt is at most
$K(U_0-u)$, with $u$ the starting leader probability. The chance
of upper exit is at least $A$ because $u\ge 2A$. Earlier grid
termination only reduces the probability of needing another
attempt. Hence $0\le D_h\le c_+M$. The same time bound $M$
applies to the off-grid probes at level $b$.

If a node is a corner of a mesh box containing a point with
maximum posterior $b$, a fixed cell's log odds differ from
those at the point by at most $2h$. This uses the same
multiplicative bounds on the sum of all other weights.
At a nonterminal corner the leader satisfies $u\ge b_{-2h}$.
The inverse logit has derivative at most $1/4$, so
$U_0-u\le 5h/4\le2h$. The chance of needing another attempt is
at most $(U_0-u)/A$. We have shown
\begin{equation}\label{near}
         D_h\le 2h c_+(K+M/A)
\end{equation}
at all such corners, including marked ones.

\paragraph{Lower bound by interpolation.}
Extend $H_h$ multilinearly in the original weights on each box.
It is separately convex inside the intersection of the open
grid box and $\mathcal D$. Indeed, a possible change of slope
on a coordinate line occurs at a knot. The jump of slope is a
convex combination of the corresponding jumps at the transverse
corners. All those central knots have maximum posterior below
$b_{2h}$ by the log odds bound. At a knot on a transverse box
edge marked because $|k_j|=m$ for $j\ne i$, both neighbors and
the knot have values of $G_c$, again giving a nonnegative jump.
For all other knots the sign follows from \eqref{LP}.
This is the reason for the small increase in the grid threshold.

Denote interpolation by $I$. Throughout each box
\[
 0\le IG_c(z)-G_c(z)\le n c_+ e^7 h^2 S(z).
\]
For example, interpolate one coordinate at a time. On the box
the second derivative in direction $i$ is at most
$c_+ e^3 S(z)/z_i^2$ by \eqref{G} and the side length is at
most $e h z_i$. The one-dimensional interpolation remainder
and a telescoping sum give the displayed coarse bound.
Since $IS=S$, inequality \eqref{near} yields
$(IH_h-G_c)/S\le Lh$ on the confidence boundary, and also on
the box boundary where all face nodes are marked. Apply
\eqref{verifyeq} to the interpolant, up to the earlier of true
exit and box exit, for any finite-cost policy. Its cost up to
that point is bounded by the full cost. This proves the first
inequality of \eqref{sandwich}.

\paragraph{Upper bound by actual observation.}
The expected time of the optimizing marked-grid policy before
any early stop is at most $F$, since its cost is at most $c_+M$.
Under the mixture, each log weight increment has drift rate of
absolute value at most one and martingale variance rate at most
two. The expected maximum absolute displacement of any given
log weight up to marked exit is at most $F+\sqrt{8F}$, by the
$L^2$ maximal inequality and localization. Box exit requires a
displacement $mh$ in at least one coordinate. A union bound and
the off-grid cost bound $c_+M$ give the last inequality.
The grid policy and its fallback require only the observation
history and locally finitely many switches. This follows also
from the finite expected number of steps and fallback attempts.
\end{proof}

The program uses $(2m+1)^n$ nodes. The rate in
Theorem~\ref{grid} is a guarantee of accuracy, with exponential
dependence of storage on dimension. An inflated threshold is
used for computing the policy only. The physical search always
stops on the original confidence event.

\section{What the general characterization decides}

The envelope gives an additional exact criterion for a proposed
policy. For a finite-mean single-cell search with $H_c$ as in
Theorem~\ref{envelope}, optimality is equivalent to
$H_c(Z)$ being a reference local martingale up to exit.
Sufficiency follows from Lemma~\ref{verify}. For necessity,
localize inside the cone. The expected increase of the stopped
reference submartingale is nonnegative and nondecreasing along
any nested exhaustion. By \eqref{verifyeq} with its difference
retained, the limit of these increases is the excess cost times
$S(z)$. Here the normalized difference at the terminal time is
zero and uniformly bounded. Thus under optimality the expected
increase on every localization is zero, giving the martingale
property. In particular a whole observation interval along
an affine coordinate section of the envelope incurs no loss.

Theorems~\ref{three} and \ref{s-four} give attaining policies
for all priors in three and four cells. In higher dimensions we
obtain policies for the ranges of Theorems~\ref{high},
\ref{s-large} and \ref{s-low}. Outside these ranges the pooling
criterion and the finite programs still apply. A weak limit of
pure grid laws can have fractional covariance rates. Proving
single-cell attainment in general would require a further argument.

In higher dimensions the sign change
in \eqref{s-limitcorner} rules out a universal solution based
solely on the top two current ranks. It leaves open how to
continue optimally after entering a region of strict improvement,
whether further ranks are ever required, and exact single-cell
attainment for general $n\ge5$ at arbitrary confidence.

\par\medskip
\noindent\textbf{Use of AI.}
OpenAI Codex was used extensively for literature searches,
mathematical exploration, argument development and writing.
AI generated substantial parts of the mathematics and text
under human direction. Parts of this work have been checked
and understood by a human. This preprint has not undergone
independent peer review or formal verification.

\end{document}